\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1in,footskip=0.46in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\AtBeginDocument{}
\usepackage{booktabs,microtype,array}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Transparent-URS, NIZK-Free, Quartic-Modulus Tight Two-Message Concurrent Quantum-Safe Blind Signatures from Plain LWE},
  pdfauthor={Qian Peng, Peiwei Wu},
  pdfsubject={Transparent uniform common randomness, statistical blindness and coherent quantum one-more unforgeability},
  pdfkeywords={blind signatures, partially blind signatures, transparent URS, plain LWE, selective abort, standard model}
}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\title{Transparent-URS, NIZK-Free, Quartic-Modulus Tight Two-Message Concurrent Quantum-Safe Blind Signatures from Plain LWE}
\author{Qian Peng\thanks{Corresponding author. Email: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}} \and Peiwei Wu}
\date{2027-01-02; revised 2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
In our earlier two-message lattice blind signature scheme, replacing the
signer's structured commitment key by uniform bits makes binding exponentially
unlikely. A user can then reproduce an inspected package without ruling out
conflicting openings. We instead apply complementary maps to one transparent,
externally supplied uniform random string (URS) of \(32((n+1)w)^2\)
independent fair bits. For every dimension at least 64 we obtain concurrent
blind and partially blind signatures with one classical request and one
classical reply. Correctness is perfect on every string and honest tape.
The protocol needs neither noninteractive zero-knowledge proofs nor random oracles.

We reduce classical and coherent quantum one-more unforgeability (OMUF) to
ordinary single-secret decisional learning with errors (LWE) at modulus
\(q=\Theta(n^4(\log n)^{7/2})\) with bounded centered binomial noise.
One LWE step switches both maps together.
For every clocked polynomial-time requester the reduction runs forward once,
losing a factor of \(262144/26505<9.891\) in advantage with zero additive error.
Each call can superpose complete requests, issuers and public fields on a fresh
affine tape; adaptive disclosures are classical. Distinct valid signatures at
undisclosed issuers require distinct
eligible calls even on repeated messages. For classical users we prove statistical
blindness over the URS against unbounded signers with malicious keys and entangled
memory, even with visible failures and adaptive balanced releases. The result is
asymptotic; polynomial costs are large. Sharp list-recovery and min-entropy bounds
quantify the setup change needed for accurate recovery from the request alone.
\end{abstract}

\section{Result and scope}\label{sec:result}

A signer sees the user's decision to accept even if no signature is ever
released. Conversely, a requester can superpose many requests in one call.
The two experiments in \S\ref{sec:experiments} reflect this asymmetry:

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Requester & One coherent XOR call uses one fresh, erased affine tape.\\
Disclosure & Issuer keys may be requested adaptively, but only classically.\\
Blindness & Users are classical; releases permute the same successful sessions.\\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}[Transparent-URS two-message issuance]\label{thm:main}
Let \(n\ge64\). Publish once a transparent uniform random string (URS) of
exactly \(LM=32((n+1)w)^2\) independent fair bits, with \(w\) as in
\S\ref{sec:parameters}. There is no secret setup algorithm, rejection test,
erasure assumption for setup, or distributor state. In the experiments of
\S\ref{sec:experiments}, the protocol of \S\ref{sec:maps}--\S\ref{sec:protocol}
gives concurrent blind and partially blind signatures with one classical
request and one classical response, perfect correctness for \emph{every}
public string and honest tape, and unconditional statistical blindness
satisfying~\eqref{eq:blindness} over the public string, including malicious
keys, entangled signer memory, observable failures, and adaptive balanced
releases. No classical or quantum random oracle, nonprogrammable oracle,
noninteractive zero-knowledge (NIZK) proof, or auxiliary proof system is used.
The sole computational assumption is ordinary single-secret decisional LWE
with the sample law of \S\ref{sec:parameters} and modulus
\[
 q=P=\Theta(n^4(\log n)^{7/2}).
\]
For every clocked quantum polynomial-time requester \(\mathcal A\), there is
a uniform decision algorithm \(\mathcal D\) on one ordinary single-secret
decision LWE input such that
\begin{equation}\label{eq:main}
 \Pr[\mathrm{OMUF\ win}]
 \le \frac{1048576}{106020}\left|\Pr_{\mathrm{LWE}}[\mathcal D=1]
                         -\Pr_U[\mathcal D=1]\right|.
\end{equation}
The advantage factor reduces to \(262144/26505<9.891\), with zero final
additive error. The reduction makes one forward invocation without requester
inversion, state copying, or restart, and is classical whenever the requester
and its calls are classical.
\end{theorem}

Only advantage loss is constant in~\eqref{eq:main}; time and samples grow as
large polynomials. For exactly one execution, a branch needing none can run
and discard an independent real interaction within the requester's clock.
The external URS can be sampled in public but must be authentic and unbiased.
Theorem~\ref{thm:main} excludes signer selection or grinding. Here \emph{plain}
describes LWE, not setup: the reserve in \S\ref{sec:loss} uses unconditioned
samples, including zero top columns.

\paragraph{One array, two roles.}
In v1.2.0~\cite{v120} the request key was uniform, the signer key a genuine
LWE array. On a uniform key the old signer map hides the bit so well that the
two supports almost always intersect (\S\ref{sec:sub-audit}). Our new map
shares the request array. After a single switch we compare at each programmed
key, even given its witness, with a \emph{fresh commitment to zero at that key},
not a uniform string. Possible disclosures still require consistent openings.
Earlier versions~\cite{original,previous,v120} serve only as context.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}*{4}{>{\raggedright\arraybackslash}p{0.235\textwidth}}@{}}
\toprule
Role on \([C\mid y]\) & Uniform array & \(y=Cv_T+e_T\) & Last use of opening \\
\midrule
User request & Hiding on average~\eqref{eq:lhl-req} & Total assignment; opposite side erasable (Lemma~\ref{lem:assignment}) & User keeps the coins for local decoding. \\
Signer key and pad & One binding event for all openings (Lemma~\ref{lem:binding}) & Hiding at fixed witness (Lemma~\ref{lem:hiding}) & Key: disclosure. Pad: validation before simulation. \\
Sender labels & Activation fixes a vector per color. & Hide inactive labels only after hiding the tape. & Inspection keeps both sides; evaluation opens one. \\
\bottomrule
\end{tabular}
\par\smallskip
One array halves the setup length relative to two: 865,280,000 bits at dimension 64.
Correctness holds everywhere; binding is probabilistic on real strings and fails on programmed ones.
\end{center}

\paragraph{Proof outline.}
After the construction (\S\ref{sec:parameters}--\S\ref{sec:protocol}),
\S\ref{sec:blindness} proves blindness on the real URS and outlines the requester
proof. Sections~\ref{sec:twomatrix} and~\ref{sec:obstruction} examine array reuse
and the limits of request-only extraction.

\subsection{Security experiments}\label{sec:experiments}

For \(n\ge64\) the user hides an \(n\)-bit message. Both parties agree on the
public field \(I=(0,0^n)\) for blind signing or \(I=(1,\mathrm{info})\) with
\(n\)-bit common information for partially blind signing. Decoding checks the
domain, ranges, required zero padding and exact public lengths, ignoring no
bits. Fields follow the specified order, arrays increasing index order and
matrices column order. Integers start with the low bit. Failure has its own
flag and a unique all-zero payload.

\paragraph{Requester.}
Given the public URS \(\mathcal K\), the requester controls concurrency, scheduling,
aborts and delivery. Honest issuers register adaptively at distinct handles with
independent tapes. They are stateless and retain no call tapes. Classical disclosure
returns all retained secrets of a handle, consistently on repeats.
Before each atomic call it fixes any efficient classical eligibility predicate on registered
handles and fields. The address \(x\) includes the handle, field and \emph{entire} purported
request. The field in the request is the field used for eligibility; reject a mismatch if
encoded twice. Invalid or ineligible addresses give failure. Following the quantum
superposition signing-query paradigm of Boneh and Zhandry~\cite{bz13}, a coherent call is
\[
|x,z\rangle\ \longmapsto\ |x,z\oplus F_j(x)\rangle .
\]
The address, validity bit, answer and reference all remain unmeasured.
If the ordinary algorithm needs \(b\) independent fair bits, a fresh private uniform
binary matrix has \(b\) rows and one more column than the public address width.
Its product with \((1,x)^t\) over \(\mathbb
F_2\) supplies the coins at each address.
With canonical padding at the call width, the oracle computes, XORs and uncomputes,
then erases this \emph{one tape per call}. Each application counts once, even if
aborted, repeated, superposed or unsuccessful. There is no inverse with an old tape.
The requester's clock bounds handles and widths; the protocol needs no session bound.

Each distinct valid \((i,I,m,\Sigma)\) in the final classical list at a registered,
never-disclosed handle contributes one vertex. Its neighbors are the calls at which
that handle and field were eligible. The requester wins if no matching covers these
vertices. Thus \(q_c+1\) distinct outputs suffice in \(q_c\) calls even with repeated
messages. Two signatures on the same \((i,I,m)\) need two eligible calls if they
differ, but a duplicate needs none beyond the first. Alternating-path augmentation
tests this efficiently: the symmetric difference with any larger matching supplies
an augmenting path. Basis addresses and a zero target give the ordinary classical
experiment, where publicly invalid requests may be rejected locally at no call cost.

\paragraph{Signer.}
An arbitrary quantum signer and reference, initialized independently of the hidden bit and
setup coins, see the URS. The signer chooses even malicious public keys, fields and
message pairs adaptively. One common bit \(\beta\) selects the message in each pair. Honest
users have private independent coins and classical ports, measuring a supplied response in
the computational basis once. Sessions may interleave arbitrarily. Aborts and each success
flag are visible. Invalid public syntax has side-independent rejection. For release the
signer supplies an ordered list of public labels \((pk,I,m)\) and two bijections to the
\emph{same set} of unreleased successful sessions. Both must match the labels in their
respective message columns. Reject an invalid request publicly. Otherwise give the signatures
in label order via the selected bijection and mark that set released. Repeated messages and
adaptive batches are allowed. No user state or session identifiers accompany releases.
Compare entire final views including the URS and residual quantum registers by half trace
norm.

\section{Parameters and elementary tools}\label{sec:parameters}

Local tests, not circuit depth, set the modulus. At most \(3h\) reads bound
the lift norm by \(\Lambda\); sampling gives radius \(V\). Their product sets
\(U_0\), hence \(T_0\) and, with the transfer constraint, the lower bound on \(q=P\).

All logs used for lengths are base two. Write \(a=\lceil\log n\rceil\), \(r_2(x)=\lceil\sqrt
x\rceil\), \(d_2(x)=2^{\lceil\log x\rceil}\). For a candidate integer \(w\ge4a\) set
\begin{equation}\label{eq:parameters}
\begin{array}{@{}lll@{}}
 P=2^w,\quad\ell=w,& h=nw,\quad M=(n+1)w,& \Delta=P/2,\quad\eta=2^{-h},\\
 E=16n,& l=8h,\quad d=9h,&p=2h,\quad r_I=n+1,\quad\kappa=r_I+n+h,\\
 L=32M,\quad J=8M,& W=d_2(L+1),& D_t=256W,\quad K_{\mathrm{tr}}=32D_t,\\
 s_d=r_2(d),& B=16d s_d,\quad V=2B+s_d,& \Lambda=96h^2,\\
 U_0=4\Lambda V,& T_0=2E+16r_2(n)U_0,&\lambda=15/16.
\end{array}
\end{equation}
The width is the \emph{least} candidate satisfying
\begin{equation}\label{eq:width}
P\ge\max\{256 W L D_t E,\ 64(2T_0+1)\},\qquad R_e=P/(8W).
\end{equation}
Here \(R_e\) is assigned after the test. It is an integer power of two, as are
\(D_t,K_{\mathrm{tr}}\), with \(D_t\mid P\). The transfer range is distinct from the OMUF
loss in~\eqref{eq:main}.

The first threshold is \(\Theta(n^4w^3)\). The second is \(\Theta(\sqrt
n\,h^{7/2})=\Theta(n^4w^{7/2})\). For sufficiently large \(n\), the candidate
\(4a+4\lceil\log a\rceil+64\) suffices: its power of two is at least \(2^{64} n^4 a^4\),
whereas both thresholds there are \(O(n^4 a^{7/2})\). Exponential growth in \(w\) ensures
termination at every fixed \(n\), so the least width is \(\Theta(\log n)\) and the search is
polynomial. Eventually it exceeds \(4a\). Applying~\eqref{eq:width} at that width and using
failure at the preceding width proves the two-sided order in \S\ref{sec:result}, including
power-of-two rounding. The following table gives the first admissible widths for four
dimensions.

\begin{center}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
\(n\) & \(w\) & \(q\) & \(h\) \\
\midrule
64 & 80 & \(2^{80}\) & 5120 \\
128 & 84 & \(2^{84}\) & 10752 \\
256 & 88 & \(2^{88}\) & 22528 \\
1024 & 96 & \(2^{96}\) & 98304 \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Minimal width at \(n=64\).}
Here \(L=2080w\), \(E=2^{10}\) and the first threshold in~\eqref{eq:width} is
\(2^{26}W^2L\). For \(24\le w\le77\) even \(2^{26}(2080w)^3>2^w\): the ratio
to \(2^w\) decreases on this interval and exceeds one at 77. For \(w=78,79\),
\(W=2^{18}\) and the threshold divided by \(2^w\) again decreases. At 79 the
threshold is \(757792246547988380385280>2^{79}\). At 80 the two thresholds are
\(767384553466317347225600\) and \(52286827133021454598208\), both below
\(2^{80}\). Thus 80 is the strict minimum under~\eqref{eq:width}, not a lower
bound on the width of other constructions.

Arithmetic is in \(\mathbb Z_P\) unless stated otherwise. We use centered magnitude
\(|\cdot|_P\), low-bit-first expansion \([\,\cdot\,]\) by column and integer intervals
\(\mathcal I_b=[-b,b)\cap\mathbb Z\). Encode finite integer intervals by offset in the least
sufficient fixed width. Reject unused codes. Vectors are columns. Norms are Euclidean for
vectors and induced Euclidean for matrices. All draws are independent and uniform on the
specified sets unless stated otherwise. Within any array notation a superscript \(t\) on a
vector or matrix means transpose. We write \(\operatorname{TV}\) for half the \(\ell_1\)
distance of probability vectors.

\paragraph{Decision input.}
Independent uniform columns \(a_i\in\mathbb Z_P^n\) have responses \(a_i^t v+e_i\) for one
common uniform \(v\in\mathbb Z_P^n\), or independent uniform responses. Each \(e_i\gets\chi\)
is a sum of \(16n\) independent differences of independent fair bits. Thus it is symmetric,
supported in \([-E,E]\), with variance \(8n\). No conditioning of the columns is used. Write
\(g(D)=\Pr_{\mathrm{LWE}}[D=1]-\Pr_U[D=1]\). The only computational assumption for negligible
OMUF success is negligible absolute decision advantage for this law with polynomial sample
count in the respective adversary class. The bound itself is an inequality of experiments.

\paragraph{Hash estimate.}
Let \(C\) be a uniform matrix with \(b\) rows independent of a binary column \(r\) and side
data \(Y\). The distance in total variation of \((C,Y,Cr)\) from the law with a fresh uniform
last field is at most
\begin{equation}\label{eq:hash}
\frac12\sqrt{P^b\,\mathbb E_Y\sum_x\Pr[r=x\mid Y]^2}.
\end{equation}
Two distinct binary columns differ in a unit coordinate, so collide with probability
\(P^{-b}\). At each side value, subtracting \(P^{-b}\) from the expected sum of squared
output masses gives the expected squared Euclidean distance from uniform. The collision
calculation bounds this by the input collision probability. Cauchy--Schwarz first over
outputs and then over the matrix and side data gives the claim. Translation by a fixed
vector at fixed matrix and side data preserves distance to uniform. For \(b=n\) and at least
\(7h\) independent bits the bound is at most \(\eta^3\). The same estimate holds for
differences of two independent binary columns by fixing the second, and for coordinates with
independent low bits by fixing their high parts. For products use the sum of distances at the
\emph{same fixed matrix} and then average. We use the triangle inequality and contraction
under common stochastic continuations throughout.

\paragraph{One private comparison.}
Public matrices occupy disjoint top columns of the decision input. From these
columns and independent coins alone, the simulation selects at most one nonzero
integer relation \(z\) of norm at most \(U_0\) with zero modular product. Selection
thus has the same law at both endpoints. The test rejects an empty selection;
otherwise it checks the reserved response sum for centered magnitude at most
\(16r_2(n)U_0\). Under LWE the sum
reduces to an independent-error combination of variance at most \(8nU_0^2\), hence failure
probability at most \(1/32\) by the second moment. For uniform responses, equal fiber
sizes give equal mass to each multiple of \(g_0=\gcd(P,z_1,\ldots)\le U_0\).
At most \(1+32r_2(n)U_0/g_0\)
such multiples pass. Thus the uniform pass probability is at most
\((32r_2(n)U_0+U_0)/P<1/32\) by~\eqref{eq:width}. Subtracting the two conditional
probabilities gives
\begin{equation}\label{eq:private}
g(D)\ \ge\ \lambda\Pr[\mathrm{selection}].
\end{equation}
Padding with zeros to any polynomial number of columns does not change the estimate. This
calculation and \S\ref{sec:programming} use the variance, while perfect correctness uses the
whole error support.

\section{\texorpdfstring{T\kern.045em}{T}wo maps on one uniform matrix}\label{sec:maps}

Read the transparent URS bijectively as \(\mathcal K=[C\mid y]\in\mathbb Z_P^{L\times(n+1)}\),
using \(w\) bits per entry. The two aliases \(K_T,K_P\) always denote this same array. The
real sampler simply publishes the \(LM\) uniform bits. The programmed sampler, used only
inside the OMUF proof, draws uniform \(C\in\mathbb Z_P^{L\times n}\), \(v_T\gets\mathbb
Z_P^n\), and \(e_T\gets\chi^L\) independently and sets \(y=Cv_T+e_T\). In particular \(v_T\)
is independent of the decision secrets of all later tests. No key carries a mode flag. While
the dual-mode approach to oblivious transfer follows Peikert, Vaikuntanathan, and
Waters~\cite{pvw08}, our construction pairs two complementary commitment maps on the same
uniform array so that real-world blindness and programmed-world simulation never demand both
modes simultaneously.

\subsection{Request map and the discarded side}\label{sec:transfers}

Equation~\eqref{eq:width} implies \(LE<P/4\), \(D_tLE+P/D_t<P/2\), \((L+1)R_e\le P/8\), and
\(E<P/4\). Indeed \(D_tLE/P\le1/(256W)=1/D_t\). Decode a residue to one in \([P/4,3P/4)\)
modulo \(P\) and zero elsewhere. For a bit \(b\) define
\[
 \mathsf{Req}_{\mathcal K}(b;r)=(C^tr,y^tr+\Delta b),\qquad r\gets\{0,1\}^L.
\]
Write \(d_{\mathcal K}\) for the total variation distance of a fresh request for zero from
uniform at the fixed array \(\mathcal K\). Translation gives the same quantity for one. Over
the uniform string,~\eqref{eq:hash} yields
\begin{equation}\label{eq:lhl-req}
 \mathbb E d_{\mathcal K}\le\tfrac12\,2^{(M-L)/2}
   =2^{-1-31M/2}\le\tfrac12\eta^{12}.
\end{equation}
The exponent uses \emph{all \(n+1\) output residues}. At a programmed key, subtracting
\(v_T^t u\) from the last coordinate of an honest request \(c=(u,z)\) leaves \(\Delta
b+e_T^tr\), which determines the bit exactly. For arbitrary requests we use the stronger
total-assignment property below.

Allow \emph{every} pair \(c=(u,z)\) of the right residue dimensions as an address. For each
bit of each string on side \(j=0,1\) take \(J\) XOR shares with the prescribed parity by
choosing the first \(J-1\) uniformly. For each share \(\gamma\) send
\begin{equation}\label{eq:transfer}
Y=C a'+k y+e',\qquad Z=(a')^tu+k(z-j\Delta)+\gamma\Delta+\zeta
\end{equation}
with independent uniform \(a'\in\mathbb Z_P^n\), \(k\in[0,K_{\mathrm{tr}})\cap\mathbb Z\),
\(e'\in\mathcal I_{R_e}^{L}\) and \(\zeta\in\mathcal I_{R_e}\). All tapes are fresh even for repeated
use of a request. For side \(j=b\), \(Z-Y^tr=\gamma\Delta+\zeta-(e')^tr\),
so~\eqref{eq:width} gives correct decoding on \emph{every} tape and every key. XOR the
decoded shares.

\begin{lemma}[Assignment for all requests]\label{lem:assignment}
At a programmed key one can efficiently assign a side \(b(c)\) to every \(c\) using the secret
\(v_T\). At fixed \(c\), replacing the string on the other side by zeros costs at most its bit
length times \(8^{-J}\) in variation. The assignment agrees with every honest opening.
\end{lemma}

\begin{proof}
We seek a small shift that nearly interchanges share values on one side.
Write \(v=v_T,e=e_T\) and \(s=z-v^tu\). To find \(1\le d'\le D_t\) and integer
\(z'\) with \(|d's-z'P|\le P/D_t\) on integer representatives, partition \([0,P)\)
into \(D_t\) equal intervals. Scan the residues \(0,s,\ldots,D_ts\) in order,
subtracting the earliest occupant's index from that of the first repeat.
The scan and divisions cost polynomial time since \(D_t=O(nw)\). Halving \(d',z'\)
together while both are even preserves the inequality. If the reduced \(d'\) is odd,
let \(u'=d'\) and \(j=1\). Otherwise \(z'\) is odd and we take \(u'=d'/2,\ j=0\). In both cases
\[
1\le u'\le D_t,\qquad
|u'(s-j\Delta)-\Delta|_P\le P/D_t.
\]
Our assignment is \(b(c)=1-j\). For an opening on side \(j\) the left side would be at least
\(\Delta-D_tLE>P/D_t\) by~\eqref{eq:width}, so this choice is consistent.

To see what the discarded side reveals, write \(\bar a=a'+kv\), uniform independent of
\(k\). Then \(Y=C\bar a+ke+e'\), \(Z=\bar
a^tu+k(s-j\Delta)+\gamma\Delta+\zeta\). To compare shares zero and one, couple \(\bar a\)
identically and the second multiplier to the first plus \(u'\) on their overlap. The cost
outside the overlap is at most \(D_t/K_{\mathrm{tr}}\). Centered translations of the noise
boxes cost at most their absolute shifts divided by the interval lengths, added over
coordinates. Modular reduction contracts this bound. Thus the single-share distance is at
most
\[
D_t/K_{\mathrm{tr}}+(LD_tE+P/D_t)/(2R_e)
\le \tfrac1{32}+4W\big(\tfrac1{256W}+\tfrac1{256W}\big)
=\tfrac1{16}<1/8.
\]
The parity-zero law minus the parity-one law is \(2^{1-J}(P_0-P_1)^{\otimes J}\) for the two
single-share distributions \(P_0,P_1\), by expanding the product. Its half \(\ell_1\) norm is
the \(J\)-th power of their distance. The product bound gives the string claim.
We may fix labels and other independent data but \emph{not reveal the transfer
coins}. We therefore remove the opposite inspection transfer before treating the
remaining label transfers.
\end{proof}

\subsection{Signer commitment map}\label{sec:signer-com}

For each bit \(b\) sample \(\gamma_1,\ldots,\gamma_J\) uniformly subject to
\(\bigoplus_{i=1}^J\gamma_i=b\). Draw \(a_i\gets\mathbb Z_P^n\) and
\(f_i\gets\mathcal I_{R_e}^L\) independently per share, and publish
\begin{equation}\label{eq:signer-com}
 \mathsf{Bind}_{\mathcal K}(b;o)
 = (C a_i+f_i+\gamma_i y)_{i=1}^J .
\end{equation}
The opening seed \(o\) lists the first \(J-1\) share bits followed by the \(J\) pairs
\((a_i,f_i)\) in order. To open at a supplied bit, derive the last share by parity, check
every range, and recompute~\eqref{eq:signer-com}. All seeds of the indicated width are valid.
Denote the seed width and commitment width in bits by
\[
 b_o=J-1+J\big(h+L(1+\log R_e)\big),\qquad b_c=JLw.
\]
Every commitment uses a fresh independent seed. Write \(\mathsf{Dummy}_{\mathcal K}\) for the
\emph{distribution} of~\eqref{eq:signer-com} on bit zero with a fresh seed; separate draws
from \(\mathsf{Dummy}_{\mathcal K}\) use independent coins.

\begin{lemma}[Simultaneous binding in the real world]\label{lem:binding}
Define the global bad-string event
\[
 \mathcal B=\bigl\{\,y\in C\mathbb Z_P^n+(\mathcal I_{R_e}-\mathcal I_{R_e})^L\,\bigr\}.
\]
Outside \(\mathcal B\), every instance of~\eqref{eq:signer-com} binds its bit simultaneously,
even for adversarially chosen strings and openings. Over the uniform URS,
\begin{equation}\label{eq:binding}
 \Pr[\mathcal B]\le\beta_P=P^n\left(\frac{4R_e-1}{P}\right)^L
 < 2^h(2W)^{-L}\le\eta^{31}.
\end{equation}
\end{lemma}

\begin{proof}
Two openings of opposite parity must disagree in at least one share. Equating that share for
zero and one gives \(y=C(a_0-a_1)+f_0-f_1\). Conversely, any such decomposition yields an
overlap on one share and hence on opposite-parity words using equal remaining shares.
Conditional on \emph{any} \(C\), at most \(P^n(4R_e-1)^L\) vectors \(y\) lie in the
indicated set. Uniform \(y\) and \(L\ge32h\) give~\eqref{eq:binding}. No union bound over
issuers, sessions, commitments, or tape lengths is needed. This event is used for analysis
only.
\end{proof}

\begin{lemma}[Pointwise statistical hiding at a programmed key]\label{lem:hiding}
At each fixed programmed key \(\mathcal K=[C\mid Cv_T+e_T]\), even given its witness
\((v_T,e_T)\), the distribution of~\eqref{eq:signer-com} on either bit has total variation
distance from \(\mathsf{Dummy}_{\mathcal K}\) at most
\begin{equation}\label{eq:hiding}
 \epsilon_P=\left(\frac{LE}{2R_e}\right)^J
 \le\left(\frac{1}{64D_t}\right)^J\le 8^{-J}\le\eta^{12}.
\end{equation}
\end{lemma}

\begin{proof}
For share one the output is \(C(a+v_T)+f+e_T\). Couple \(a+v_T\) to the uniform \(a\) for
share zero. Before modular reduction, the total variation distance between the two shifted
boxes is at most \(\sum_{i=1}^L |(e_T)_i|/(2R_e)\) by interval overlap. Applying the linear
map and adding \(Ca\) cannot increase total variation distance. The parity tensor identity
from Lemma~\ref{lem:assignment} then raises the single-share distance to the \(J\)-th power,
and \(LE/(2R_e)=4WLE/P\le 1/(64D_t)\) by~\eqref{eq:width}. Every programmed key lies in
\(\mathcal B\), so the two single-share laws overlap pointwise. Neither~\eqref{eq:hiding} nor
Lemma~\ref{lem:assignment} applies to coins that must remain visible.
\end{proof}

\subsection{Reusing the same uniform array in both roles}\label{sec:reuse}

The coins in~\eqref{eq:transfer},~\eqref{eq:signer-com} and the protocol tapes are
disjoint. Blindness (\S\ref{sec:blindness}) uses simultaneous binding at each
\(\mathcal K\notin\mathcal B\), then averages
\(\mathbf{1}_{\mathcal B^c}d_{\mathcal K}\le d_{\mathcal K}\) over the real URS. We never
treat the conditional law on \(\mathcal B^c\) as uniform on all strings. In OMUF
(\S\ref{sec:channels}--\S\ref{sec:fresh}) one decision step replaces \(\mathcal K\)
globally. At the fixed programmed key \emph{and} witness \((v_T,e_T)\),
Lemma~\ref{lem:assignment} and~\eqref{eq:hiding} hold for every message despite
correlations through the array, provided seeds are fresh. For \(J_X\) in
\S\ref{sec:symmetry} we change the marginal before appending a common conditional
disclosure law.

\section{Signature core}\label{sec:core}

\emph{Prepare} takes a validated signing input and a tape, but no field or
message. It returns a public body and a private bank. \emph{Complete} selects
bank entries using the field, message and body digest. \emph{Verify} checks
the resulting signature from public data alone. Section~\ref{sec:signature}
specifies these interfaces; the lifts and sampler below implement preparation.

\paragraph{Notation key.}
The signed digit matrix \(D\) is local to a lift; in \S\ref{sec:interpolation}
\(D\) counts slots. The loss \(K\) is a scalar, not the public array \(\mathcal K\).
The setup witness \(v_T\), label secret \(v\) and record secret \(\theta\) are
sampled independently. We write \(\mathsf R\) for a table experiment and
\(R\) for a box radius, for example \(R_e\) in \(\mathcal I_{R_e}\).

\subsection{Small lifts for short computations}\label{sec:lifts}

Let \(G=I_n\otimes(1,2,\ldots,2^{w-1})\), so \(G[z]=z\). There are two digit maps. Opening a
syndrome uses ordinary bits. Matrix evaluation uses the following deterministic signed map.

\paragraph{Signed matrix digits.}
Given \(Y\in\mathbb Z_P^{n\times h}\), compute \(D=\mathrm{Dig}(Y)\in\{-1,0,1\}^{h\times h}\)
with \(GD=Y\) and \(\|D\|\le2\sqrt h\). To prove this, first consider a random column. On
each residue of a column start a carry at zero. In increasing bit order add the carry to the
current bit to get \(t\). If \(t\) is even set the next carry to \(t/2\), otherwise choose
the next carry uniformly in \(\{0,1\}\). The digit is \(t-2\,\mathrm{next}\); the final
carry is discarded. The expansion telescopes modulo \(P\), and every digit has conditional mean zero and
absolute value at most one. Thus a random column \(x\) satisfies \(\mathbb E xx^t\preceq
I_h\).

Start \(S=0,b=2h\). Maintain \(S\prec bI\) and \(\operatorname{tr}(bI-S)^{-1}\le1/2\). Before
choosing the next column set
\[
A'=((b+2)I-S)^{-1},\qquad
c=\operatorname{tr}(bI-S)^{-1}-\operatorname{tr} A'\ge2\operatorname{tr}((A')^2)>0 .
\]
The inequality holds eigenvalue by eigenvalue. The expectation of \(x^t(A'+(A')^2/c)x\) is at
most \(\operatorname{tr}A'+1/2\le1\). Fix each free carry to minimize this conditional
expectation, with ties going to zero. Future cross terms have zero expectation and the future
diagonal terms follow by a two-state carry scan. A nonzero chosen column has \(x^t A'x<1\)
and \(x^t(A')^2x/(1-x^t A'x)\le c\). The first gives positivity after the rank-one
subtraction by conjugating with \((A')^{1/2}\). Direct multiplication gives the new inverse
\(A'+A'xx^t A'/(1-x^t A'x)\). Hence replacing \(S\) by \(S+xx^t\) and \(b\) by \(b+2\)
preserves both invariants, also for zero. At the end \(DD^t\prec4hI\). All choices use
rational arithmetic. Recomputing inverses from the integer matrices gives polynomial bit
complexity by the determinant bound. The carry probabilities have at most \(h\) random bits.

\paragraph{Masks.}
To represent a bit \(\xi_i\) under a base \(A\) of size \(n\times l\), publish
\(V_i=AR_i+\xi_i G\). Draw two independent fair binary matrices \(R_i^+,R_i^-\) of size
\(l\times h\) and put \(R_i=R_i^+-R_i^-\). If \(\|R_i\|>16\sqrt h\), replace both matrices by
zero. Retain only the resulting pair if retention is called for. Validate binary entries and
\(256h I-R_i^tR_i\succeq0\) when checking a private pair. This is an exact polynomial test by
rational symmetric elimination, pivoting on positive diagonal entries and requiring a zero
diagonal to have a zero row, rejecting negative diagonals. Schur complements preserve the
test and their entries are ratios of minors.

Before replacement, for any fixed unit \(u,v\), the moment generating function of \(u^tR_i
v\) at \(z\) is at most \(\exp(z^2/4)\). This follows by multiplying
\(\cosh^2(zu_jv_k/2)\le\exp(z^2u_j^2v_k^2/4)\). The two-sided tail at \(t\) is at most
\(2e^{-t^2}\). A maximal \(1/4\)-separated set of a unit sphere in dimension \(b\) has at
most \(9^b\) elements by disjoint balls of radius \(1/8\), and is a covering net.
Approximating two unit vectors by the nets costs at most half the operator norm. Thus
replacement probability is at most \(2\cdot9^{l+h}e^{-64h}\le\eta^4\). At uniform \(A\)
independent of the represented bits, the marginal representation of any one bit costs at most
\[
h\eta^3+\eta^4\le(h+1)\eta^3
\]
to replace by uniform by~\eqref{eq:hash}, first undoing the cap and fixing the negative mask.
Sum over bits at the original common base. This is a marginal statement after dropping masks.

\paragraph{Evaluation.}
For an acyclic branching program on hidden bits with public inputs fixed, a terminal bit
\(b\) has \((C,P_{\mathrm{lift}})=(bG,0)\). At a read of position \(i\) with child matrices
\(C_0,C_1\) compute
\begin{equation}\label{eq:lift}
Z'=\mathrm{Dig}(C_1-C_0),\qquad C=C_0+V_i Z',\qquad
P_{\mathrm{lift}}=P_{\xi_i}+R_i Z'.
\end{equation}
Here \(P_{\xi_i}\) is the chosen child's integer lift. Only the first two operations are
public. Shortcut public steps, and compute once per node in reverse topological order.
Substitution of \(GZ'=C_1-C_0\) proves \(C=A P_{\mathrm{lift}}+f(\xi)G\). All our programs
have at most \(3h\) hidden reads on each path. Only one child lift propagates. Consequently
\(\|P_{\mathrm{lift}}\|\le3h\cdot16\sqrt h\cdot2\sqrt h=\Lambda\) for every path, regardless
of reuse of bits and adaptive choice of public input. Public evaluation also works with
arbitrary input matrices.

The lift bound suggests the weighted norm \(|x|_*^2=\|x_L\|^2/\Lambda^2+\|x_R\|^2\)
on blocks of lengths \(l,h\).
For \(M_c=[A\mid C]\), output one gives \(M_cK'=G\) with
\(K'=\begin{pmatrix}-P_{\mathrm{lift}}\\ I_h\end{pmatrix}\). For output zero and \(|x|_*\le
V\),
\begin{equation}\label{eq:reject}
M_cx=A\rho,\qquad \rho=x_L+P_{\mathrm{lift}}x_R,\qquad
\|\rho\|\le2\Lambda V=U_0/2.
\end{equation}
Compile each indicated short program by unrolling the loops by time and configuration,
merging equal configurations at a common time. Counters, bits and a constant number of
residues take \(O(\log n)\) bits since \(w=O(\log n)\). Both time and number of
configurations are polynomial. All scans follow a fixed order: low bits first and
indices increasing.

\subsection{Bounded sampling by counting}\label{sec:sampling}

Even the fallback needs a lift. Write \(\mathrm{TG}(m)\), \(m=l,d\), for
\([U'\mid U'T+G]\) of total width \(m\), with
uniform prefix and independent binary mask \(T\). The marginal is within \(h\eta^3\) of
uniform by~\eqref{eq:hash}, since the prefix has length at least \(7h\). A lift stacks
\(-T,I_h\), with zeros appended for any extra columns. The lifts of \(\mathrm{TG}(d)\),
\([\mathrm{TG}(l)\mid C]\) and the accepting case of~\eqref{eq:lift} all satisfy
\[
M_c K'=G,\qquad |K'c|_*\le\sqrt{2h}\le s_d
              \quad(c\in\{0,1\}^h).
\]
Indeed \(\|T\|\le\sqrt{lh}\le\Lambda\), and placing the identity inside the wide prefix can
only decrease its contribution.

For integer \(b\ge0\) put
\[
\mathcal X_b=\{2z+\epsilon:\ z\in\mathbb Z^d,\ |z|_*\le b,\ \epsilon\in\{0,1\}^d\}.
\]
The representation is unique by coordinatewise floor division, including on negative
integers. The verifier checks \(\mathcal X_B\), which implies \(|x|_*\le V\). In each left
coordinate serialize in \([-2\Lambda B,2\Lambda B+1]\), in each right coordinate in
\([-2B,2B+1]\). Denote the total number of bits by \(b_x=l\lceil\log(4\Lambda
B+2)\rceil+h\lceil\log(4B+2)\rceil\).

\begin{itemize}
\item \(\mathrm{Free}\) targets the uniform law on \(\mathcal X_B\) by the capped procedure
below, with fallback zero.
\item \(\mathrm{Open}\) at syndrome \(u\) tries \(4h\) independent proposals \(y\) uniform on
\(\mathcal X_{B+2s_d}\). Form \(x=y+K'[u-M_cy]\), and return the first \(x\in\mathcal X_B\).
On exhaustion, or when a needed rank draw exhausts, return \(K'[u]\).
\end{itemize}

Every return of \(\mathrm{Open}\) solves the equation. The fallback is in the set since
\(|\lfloor x/2\rfloor|_*\le(|x|_*+s_d)/2\). Adding or subtracting a correction changes the
weighted norm of the high part by at most \((s_d+2s_d)/2\), by writing both vectors as twice
their high parts plus bits. Thus every proposal in \(\mathcal X_{B-2s_d}\) succeeds. For
every solution \(x\in\mathcal X_B\) its antecedents are exactly
\[
x-K'[c]\quad(c\in\mathbb Z_P^n).
\]
All are in the proposal set and recompute the indicated residual \(c\), so they are distinct.
Conditional on success an exact trial is uniform on the fiber.

To bound trial success let \(N_b\) count integer \(z\) with \(|z|_*\le b\). Unit cubes around
them lie in the real weighted ball of radius \(b+s_d/2\) and cover radius \(b-s_d/2\) by
rounding. Since real volumes scale as the \(d\)-th power, success is at least
\[
\frac{N_{B-2s_d}}{N_{B+2s_d}}
\ge\left(\frac{B-5s_d/2}{B+5s_d/2}\right)^d
\ge1-5ds_d/B>1/2 .
\]
\paragraph{Finite draws.}
We count the possible suffixes by length and remaining budget in
\(\sum_L z_i^2+\Lambda^2\sum_R z_i^2\le\Lambda^2 b^2\).
The empty suffix counts one for any nonnegative budget. Sum the next suffix count over
feasible integers in increasing order and unrank lexicographically by subtracting the
corresponding interval sizes. The budget and the number of choices are polynomial in \(n\).
Counts have at most \(1+d\lceil\log(2\Lambda b+1)\rceil\) bits. Among \(4h\) independent
\(\lceil\log N_b\rceil\)-bit numbers the first below \(N_b\) supplies the rank. The sampler
appends \(d\) independent low bits. The tape lengths \(b_F(b)=4h\lceil\log N_b\rceil+d\),
\(b_O=4h\, b_F(B+2s_d)\) include all unused bits.

Coupling to unlimited rank draws and exact trials bounds the distance from each reference
distribution, uniform on the set for \(\mathrm{Free}\) or uniform on the fiber for
\(\mathrm{Open}\), by
\begin{equation}\label{eq:sampler}
(4h+1)2^{-4h}\le\eta^3 .
\end{equation}
There is no analytic distribution sampler in this construction.

\paragraph{Reversal.}
At fixed matrix the exact free law given a syndrome is uniform on its fiber. Changing to a
uniform syndrome and then the reference conditional law costs the variation of the free
syndrome from uniform. For an independent uniform prefix of at least \(7h\) columns, the
latter cost averages to at most \(\eta^3\) by~\eqref{eq:hash}. Indeed condition on high parts
and all other low bits. The remaining low bits are fair independent. The distance bound at
the fixed prefix is uniform over translations, offsets and remaining columns, even if these
depend on the prefix. Accounting for both finite samplers, use \(3\eta^3\) per reversal. Sum
the fixed-prefix costs over the entire preallocated list before averaging. This also permits
different lifts for the same matrix.

\subsection{One private record, many local tests}\label{sec:record}

For each issuer use a fresh uniform \(H\in\mathbb Z_P^{n\times l}\) in its public key. Let
\(H_b(z)=[H(z\Vert 0^{l-|z|})]\) for binary inputs of length at most \(l\). For longer
fixed-length fields define \(\mathsf{Hash}_H\) by appending zeros to a multiple of \(h\),
starting with state \(0^h\), and replacing it on each block \(b\) by
\(H_b(\mathrm{state}\Vert b)\). Even on short inputs the notation
\(\mathsf{Hash}\) denotes this iteration. All comparisons are at equal input length. Distinct strings with
equal digest give a nonzero binary-difference relation on \(H\). At the last differing
state-input pair the two outputs are equal. The norm of the relation is at most
\(\sqrt{2h}\). Single bank images use \(H_b\) directly.

Only the reduction builds a complete binary tree of height \(h\) with \(h\)-bit tags at
leaves and parent \(H_b(\mathrm{left}\Vert\mathrm{right})\). Number leaves from zero. Pad a
nonempty list virtually to \(2^h\) by repetitions of its first tag. Store ancestors of actual
leaves and one default node per height. This suffices to compute the root and any path,
including paths in the padding, in polynomial time for polynomial list length.

A fixed Boolean circuit computes the root from tag \(t\), \(h\) direction bits (low
bit of leaf index first, zero for left) and \(h\) successive \(h\)-bit siblings. Public
inputs are \(t,H\). At each level order current and sibling words by conditional swap, then
compute their parent. The following layout fixes even the unused carry gates.

\begin{itemize}
\item For each bit pair \(u,v\), compute \(c=\mathrm{direction}\land(u\oplus v)\), then
\(u\oplus c,v\oplus c\), using four gates.
\item For each of the \(n\) residue rows start at zero and add the \(2h\) selected columns in
order. For each bit, with accumulator bit \(a'\), operand bit
\(z=\mathrm{input}\land\mathrm{columnBit}\), and carry \(c\), form \(t'=a'\oplus z\), sum
\(t'\oplus c\), next carry \((a'\land z)\lor(t'\land c)\). This costs six gates including
formation of \(z\). Each addition starts with zero carry and drops the last carry modulo
\(P\).
\end{itemize}

In level order and then the indicated loop order, record the output of each gate. The record
\(\pi\) consists of directions, siblings and this gate list. There is one test for every gate
equation and one for equality of each final bit to the corresponding hidden root bit. Thus
\begin{equation}\label{eq:gates}
\begin{aligned}
g_\pi&=h(4h+12h^2),\quad b_\pi=h+h^2+g_\pi,\quad
m_c=g_\pi+h,\\
\nu&=p m_c,\qquad k=(g,r'),\quad 1\le g\le m_c,\quad 1\le r'\le p .
\end{aligned}
\end{equation}
In lexicographic order we identify \(k\) with its index from 1 to \(\nu\).

The field \(\tau=(M_\tau,y_\tau)\) has \(b_\pi\) rows with \(n\) residues and one response
per row. The inner family has \(2h\) hidden positions for \([\theta],c_*\), where
\(\theta\in\mathbb Z_P^n\) and \(c_*\) is the root word. Decode any record bit by the
interval rule of \S\ref{sec:transfers} on its row of \(y_\tau-M_\tau\theta\). In the
reduction
\begin{equation}\label{eq:encrypted}
y_\tau=M_\tau\theta+e_\tau+\Delta\pi,\qquad e_\tau\gets\chi^{b_\pi}.
\end{equation}
All bits decode perfectly. Real signing chooses \(\tau\) uniformly.

For each \(g\) compile a separate program for the equation bit \(f_g\), returning one for
equality. A gate reads at most three record bits, two operands and its claimed output. Each
costs one scan of the \(h\) bits of \(\theta\) with public weights, using one residue
accumulator. A root comparison reads one record bit and one root bit. Constants and public
inputs use no hidden read. Thus each program needs at most \(3h\) hidden reads. The
\emph{same} \(\tau\) and hidden positions serve every equation. If they all pass, induction
in gate order forces the genuine path result for the submitted directions, siblings and tag.
Otherwise the first failing equation is well-defined. There is no product of all the matrices
and no probabilistic gate spot check.

\subsection{Setup, keys and the outer tests}\label{sec:setup}

The URS \(\mathcal K\) of \S\ref{sec:maps} is the only shared parameter. Each issuer
publishes the following, independently uniform of height \(n\) unless specified.

\begin{enumerate}
\item Publish \(H,c_0,C_0,C_D\) of widths \(l,1,d,h\).
\item Publish \(U\) of width \(l\), columns \(u_k\) for all \(\nu\) indices and \(2h\)
independent uniform matrices of width \(h\) for the inner positions. There is no inner secret
in the real system. For \(t,\tau\) compute \(C_g(t,\tau)\) by~\eqref{eq:lift} with base \(U\)
for test \(g\), and let \(M_g=[U\mid C_g]\).
\item Publish \(A\) of width \(l\) and a column \(u_*\). Draw an independent uniform
\(s\in\mathbb Z_P^n\) and bit \(j\). Publish the \(h+1\) representations under \(A\) of
\(([s],j)\) using \S\ref{sec:lifts}.
\item Let \(S\) comprise \([s],j\) and the \(h+1\) \emph{retained} binary mask pairs in
order, of total length \(b_X=h+1+2(h+1)lh\). Publish \(J_X\), a list of~\eqref{eq:signer-com}
commitments under \(\mathcal K\) to its bits. Retain exactly \(S\) and opening seeds \(o_X\),
besides public data.
\end{enumerate}

The signing input validation checks syntax, openings of \(J_X\), all mask bounds and all
representation equations under \(A\). The other matrices have no hidden conditions. For
\(\mathcal K\notin\mathcal B\), Lemma~\ref{lem:binding} implies that there is at most one
valid \(S\) even under a malicious key. Seeds are used only for validation.

For each triple \((a_k,b_k,y_k)\) consisting of one column and two residues compile a
\emph{separate} outer test
\begin{equation}\label{eq:outer}
f^o_k=[\,|y_k-s^t a_k-j b_k|_P\le E\,].
\end{equation}
It scans the \(h\) bits of \(s\) and then \(j\). We apply~\eqref{eq:lift} independently at each
index with the common outer representations and base \(A\), writing \(M^o_k=[A\mid C^o_k]\).
The public algorithm computes only the matrices. The reduction uses the conjunction of the
bits in~\eqref{eq:outer} to classify a win.

\subsection{Preparation, completion and verification}\label{sec:signature}

\paragraph{Prepare.}
An ordinary signing tape allocates independent fair bits even to ignored trials.

\begin{enumerate}
\item Draw independent \(l\)-bit bank points \(z_{a',b}\), \(1\le a'\le\kappa\),
\(b\in\{0,1\}\). Form the \(2h\kappa\)-bit ordered list \(o=(H_b(z_{a',b}))_{a',b}\). The
subscript of \(H_b\) means binary expansion, with the same function for both sides.
\item Draw \(r_0,r_1,\ldots,r_\nu\) independently by \(\mathrm{Free}\). Put \(r=(r_k)_k\) and
\begin{equation}\label{eq:tag}
d_t=\mathsf{Hash}_H(\operatorname{enc}(r,o)),\qquad
t=[c_0+C_0r_0+C_Dd_t].
\end{equation}
Draw uniform \(\tau\). For \(k=(g,r')\) form
\begin{equation}\label{eq:preparation}
a_k=u_k+M_g(t,\tau)r_k,\qquad b_k\gets\mathbb Z_P,\qquad
y_k=s^t a_k+j b_k+e_k,\quad e_k\gets\chi .
\end{equation}
\item Each test~\eqref{eq:outer} accepts. Obtain its lift by~\eqref{eq:lift} and draw
\(x_k=\mathrm{Open}(M^o_k,K'_k,u_*)\) independently. Let
\(Z=\operatorname{enc}(\tau,(b_k,y_k,x_k)_k)\). Return public body \((t,o,r_0,r,Z)\) and private bank.
\end{enumerate}

\paragraph{Complete.}
On \((I,m)\) select one point from each pair:
\begin{equation}\label{eq:signature}
\gamma=I\Vert m\Vert\mathsf{Hash}_H(Z),\qquad
\Sigma=(t,o,r_0,r,Z,(z_{a',\gamma_{a'}})_{a'=1}^{\kappa}).
\end{equation}
Write \(\mathrm{Sign}(pk,S,I,m;\mathrm{tape})\) for the composition of these two steps.

\paragraph{Verify.}
Check full syntax, all \(r_i,x_k\in\mathcal X_B\),~\eqref{eq:tag}, and, recomputing \(a_k\)
as in~\eqref{eq:preparation}, every public equation \(M^o_k x_k=u_*\) and all selected bank
images in~\eqref{eq:signature}. Neither \(\tau\) nor the signing secret is decoded in
plaintext at verification. Equations~\eqref{eq:lift},~\eqref{eq:outer}--\eqref{eq:signature}
and the fallback guarantees imply verification on \emph{every} tape for any syntactically
valid public key and validated signing input.

The field and tape lengths are
\begin{equation}\label{eq:lengths}
\begin{aligned}
b_Z &= b_\pi M+\nu(2w+b_x),\\
b_S &=2\kappa l+(\nu+1)b_F(B)+b_\pi M+\nu(w+32n+b_O),\\
|\Sigma|&= h+2h\kappa+(\nu+1)b_x+b_Z+\kappa l .
\end{aligned}
\end{equation}
Here \(\nu=\Theta(h^4)\), so the signature alone uses \(\Theta(h^5\log h)\) bits. The tag
hashes the entire long vector to keep a tag difference short. The digest
in~\eqref{eq:signature} covers every remaining variable field. The raw field and message
prefixes are essential to the counting argument in \S\ref{sec:table}. For instance, at
\(n=64\) equation~\eqref{eq:lengths} gives \(87{,}490{,}765{,}885{,}584{,}739{,}374{,}080\)
signature bits before any transmission overhead.

\section{Computation and its garbling}\label{sec:circuit}

To check the signer before decoding, we separate two outputs of a fixed polynomial-size
Boolean circuit. Its public data are the URS \(\mathcal K\), key, field and list \(J_d\)
of \(b_S\) commitments by~\eqref{eq:signer-com} under \(\mathcal K\).

\begin{itemize}
\item The sender's private input \(w_s=(S,o_X,d_S,o_d)\) has \(u_s=(b_X+b_S)(1+b_o)\) bits. A
validation output tests validity from \S\ref{sec:setup} and checks that \(o_d\) opens \(J_d\)
to \(d_S\).
\item The receiver's input \(w_r=(m,p_S)\) has \(u_r=n+b_S\) bits. The result circuit
computes \(\mathrm{Sign}(pk,S,I,m;p_S\oplus d_S)\) on valid inputs and returns a fixed
dummy of the same length otherwise.
\end{itemize}

Exactly one source wire supplies each private input bit to all its uses. Validation
and signing thus read the same key and pad, yet the \emph{validation subcircuit has no
receiver ancestors}. The public garbling includes the authentic active labels of the
hardwired public constants. The parameter alone fixes the circuit shape. For instance,
unrolling the bounded algorithms gives Boolean gates that update configurations and
multiplexers that select private indices. The gates have two inputs, possibly repeated,
with separate terminal copy gates for every output bit including validation. The
topological order and truth tables are common to all evaluations. No loop has a length
that depends on the tape. Let \(g_c\) be the resulting number of
gates and \(u_c\) the number of public constant sources.

\subsection{Garbling a single copy}\label{sec:package}

A public \emph{package} uses public data and requests \(\mathbf c\) for \(w_r\), but
\emph{neither} private input. Each random field uses disjoint bits of the full tape \(T\).

\begin{enumerate}
\item For each wire \(v\), pick a fair mask \(\pi_v\) and two independent uniform vectors
\(s_{v,0},s_{v,1}\in\mathbb Z_P^n\). The semantic label of bit \(b\) has color
\(c=b\oplus\pi_v\) and vector \(s_{v,c}\).
\item For each gate \(v=f(u,u')\) and physical color pair \(c,c'\), take the target child
color \(c''=f(c\oplus\pi_u,c'\oplus\pi_{u'})\oplus\pi_v\). Encode its color as \(\Delta
c''\), and each vector coordinate \(z\) of the chosen child label as the \(\ell\) symbols
\(2^{\ell-1-i}z\), \(0\le i<\ell\). For each symbol \(m_*\) emit independent uniform rows
\(A_1,A_2\) of length \(n\) and
\begin{equation}\label{eq:gate}
A_1s_{u,c}+A_2s_{u',c'}+m_*+e_*,\qquad e_*\gets\chi .
\end{equation}
\item Include active labels of public constants and the output masks. For each receiver bit
use~\eqref{eq:transfer} on its request \(c_k\) for the two labels in \emph{semantic} order.
For each private sender source, apply~\eqref{eq:signer-com} under \(\mathcal K\) separately
to the \(h\) bits of both vectors in \emph{physical color} order, with fresh \(b_o\)-bit
seeds. Send these commitments, not the active private sender labels.
\end{enumerate}

An \emph{activation} for this package contains the active private sender labels (color and
vector) for \(w_s\), and the seeds opening the corresponding physical commitments. The
receiver checks every such opening at the transmitted color, without using any receiver bit.
Outside \(\mathcal B\), Lemma~\ref{lem:binding} binds that vector for each color in every
correctly generated package.

To evaluate a gate on two supplied labels, select their physical row and subtract the two
products. Decode the color by the interval rule. For each coordinate at index \(i\) subtract
\(2^{\ell-1-i}\) times its already recovered low part. Higher bits vanish, the current bit
contributes zero or \(\Delta\), and \(|e_*|\le E<P/4\). This recovers the next bit exactly.
Thus every honest package evaluates correctly on \emph{all} label selections corresponding to
semantic inputs. In particular it can be inspected by regenerating from \(T\), with no need
to disclose \(w_s\). On arbitrary well-shaped data use the same total decoder, undoing output
masks at the end.

To specify lengths, let \(b_{\mathrm{tr}}(z)=2z((J-1)+J(h+\log K_{\mathrm{tr}}+(L+1)(1+\log
R_e)))\) be the random bit count for transferring two \(z\)-bit strings
by~\eqref{eq:transfer}. The number of wires is \(u_s+u_r+u_c+g_c\). The package tape and
activation lengths are
\begin{equation}\label{eq:tape}
\begin{aligned}
 b_T&=(u_s+u_r+u_c+g_c)(1+2h)
       +4g_c(1+h)(2h+32n)\\
    &\quad{}+u_r b_{\mathrm{tr}}(1+h)+2u_s h b_o,\\
 b_A&=u_s(1+h+h b_o).
\end{aligned}
\end{equation}
The tape lists color pairs lexicographically and entries in coordinate order, following
the orders above. Together with the public inputs it fixes the package. Neither the signing secret
nor the pad opening seeds occur in \(T\). Wire tapes are disjoint across packages.
Inspection reveals both random labels of a private sender source but not which one
the issuer uses.

\section{\texorpdfstring{T\kern.045em}{T}wo-message protocol}\label{sec:protocol}

The request hides which package of each pair the user will inspect and
which it will evaluate. One reply serves both purposes.

\begin{enumerate}
\item \emph{Request.} Draw an independent fair \(b_S\)-bit pad \(p_S\) and \(J\)
independent fair bits \(s_i\) for the pairs. With \(\mathsf{Req}_{\mathcal K}\) make
requests \(\mathbf c\) for \(m\Vert p_S\) and \(c_i^{\mathrm{sel}}\) for each \(s_i\), all
seeds fresh. Send \(I,\mathbf c,(c_i^{\mathrm{sel}})_{i=1}^J\). Retain bits and seeds. There
is no opening check on the request.
\item \emph{Response.} On public syntax or authorization failure return failure. Otherwise
draw a uniform \(b_S\)-bit \(d_S\), commit bitwise by~\eqref{eq:signer-com} as \(J_d\) with
seeds \(o_d\), and form \(w_s\). Generate two independent packages per pair, indexed 0 and 1,
on the same public data and \(\mathbf c\). For each \(i\) use~\eqref{eq:transfer} at
\(c_i^{\mathrm{sel}}\) with the following string on side \(b\),
\begin{equation}\label{eq:selector}
T_{i,1-b}\ \Vert\ \mathrm{Activation}(T_{i,b},w_s).
\end{equation}
Send \(J_d\), all public packages and these selector transfers. The affine tape of
\S\ref{sec:experiments} supplies all \(b_S(1+b_o)+J(2b_T+b_{\mathrm{tr}}(b_T+b_A))\) bits. In
particular the selector transfer coins are separate from \emph{all} package tapes.
\end{enumerate}

\paragraph{Local completion.}
Reject failure or public syntax errors. For each pair decode the selected string by its
selector bit and seed. Require exact regeneration of the entire opposite package, including
receiver transfers and sender commitments. For the selected evaluation package check its
activation openings and evaluate the validation subcircuit, requiring one. Fail the session
if \emph{any} of these checks fails. Call these the preliminary checks. They use the selector
secrets and public data only. No test of a result bit or receiver label is made here.

Only now does the user decode the chosen receiver labels with \(w_r\) and its seeds.
Each evaluation yields a fixed-length raw result even on malformed internal labels.
The user stores the strict majority of the \(J\) \emph{whole result strings} for release,
failing if the majority is absent or fails public verification. Invalid signatures in
a minority do not by themselves cause rejection. All private processing has fixed
bounds. Only the success flag and specified releases leave the user.

For honest parties~\eqref{eq:transfer},~\eqref{eq:gate}, and~\eqref{eq:selector} give exact
transfers, checks and evaluation, hence perfect correctness on every public string and honest
tape by \S\ref{sec:signature}. The order of construction is core, signing and validation
circuits, package generator, then selector transfers. The signing circuit does not generate
packages or selectors. All lengths are polynomial with no size recursion. Setup and the
deployed scheme do not take a concurrency bound.

\paragraph{Length audit and concrete margins at \(n=64\).}
The issuer adds \(b_X b_c\) public bits for \(J_X\) and retains \(b_X(1+b_o)\) secret bits.
The request beyond the field has \((u_r+J)M\) bits. Each transferred share
in~\eqref{eq:transfer} has \(L+1\) residues. Setting
\[
 \begin{aligned}
 \mathsf{ct}(z)&=2zJ(L+1)w,\\
 b_{\mathrm{pkg}}&=4g_c(1+h)(2h+w)+u_c(1+h)+1+|\Sigma|\\
 &\quad{}+u_r\mathsf{ct}(1+h)+2u_s h b_c,
 \end{aligned}
\]
the successful reply payload has \(b_S b_c+J(2b_{\mathrm{pkg}}+\mathsf{ct}(b_T+b_A))\) bits,
where the \(1+|\Sigma|\) output masks include validation. The circuit sizes \(g_c,u_c\) are
compiled with the actual widths including public \(J_X,J_d\), while activation checks of a
package's own commitments happen \emph{outside} this circuit, so neither \(u_s\) nor \(g_c\)
depends on \(b_T\). At \(n=64\), where \(w=80\), \(h=5120\), \(M=5200\), \(L=166400\),
\(J=41600\), \(W=2^{18}\), \(D_t=2^{26}\), and \(R_e=2^{59}\), the URS alone has
\(865{,}280{,}000\) bits, each~\eqref{eq:signer-com} bit commitment occupies
\(553{,}779{,}200{,}000\) bits, and each opening seed uses \(415{,}547{,}433{,}599\) bits.
The statistical margins at \(n=64\) satisfy
\[
 2\mathbb E d_{\mathcal K}\le 2^{-80600},\qquad
 \beta_P<2^{-3156480},\qquad
 \epsilon_P\le 2^{-1331200}.
\]
The first two quantities concern the real URS, whereas the third is a per-bit statistical
estimate after the computational switch; these exponents are statistical margins, not
estimates of computational security.

\section{Statistical blindness}\label{sec:blindness}

The signer sees the success flag before it asks for a release. We first show
when the user could decide that flag without decoding a single receiver label.
Write \(d_{K_T}=d_{\mathcal K}\). For at most \(Q_B\) starts let \(\rho_0,\rho_1\) be the two
final views including the URS. For \(Q_B\ge1\) we prove
\begin{equation}\label{eq:blindness}
\begin{aligned}
\tfrac12\|\rho_0-\rho_1\|_1
 &\le\min\bigl\{1,\,\beta_P+2Q_B\bigl((u_r+J)2^{-1-31M/2}+2^{-J/2}\bigr)\bigr\}\\
 &\le\min\bigl\{1,\,2Q_B\bigl((u_r+J)\eta^{12}+2^{-J/2}\bigr)\bigr\}.
\end{aligned}
\end{equation}
The second line holds also with zero starts, by equality of the views.

Fix the actual URS outside \(\mathcal B\). The signer can know this value before choosing any
public key. Call a package good if, for the actual public inputs \emph{including the supplied}
\(J_d,\mathbf c\), some tape regenerates it exactly. This predicate is mathematical and need
not be efficiently decided. A successful inspection implies goodness. In a good evaluation
package fix any one regenerating tape. The checked activation vector at each sender color has
to equal the corresponding vector of this tape by binding, even if the seed differs. The
colors determine an input \(w_s\) under the tape's masks. The validation on these labels is
exact. If it passes, there exist a valid \(S\) opening \(J_X\) and a \(d_S\) opening \(J_d\).
The two strings are individually unique by Lemma~\ref{lem:binding}. The \emph{same \(S\)}
applies to the same public key across sessions. Opening seeds have no further effect. Every
such good package on an honest request must therefore give precisely the signature in
\S\ref{sec:protocol} on tape \(p_S\oplus d_S\). It always verifies, even on malicious public
keys that pass validation.

Consider the event that all inspected packages are good but at least \(J/2\) selected
evaluation packages are bad. Ignore outright failures with no well-shaped response. Its
probability is bounded per started session by
\begin{equation}\label{eq:inspection}
Jd_{K_T}+2^{-J/2}.
\end{equation}
The timing of the comparison matters. From a named session's first message until the
user measures its answer, nobody reads that session's private selector seeds. If there
is no answer, the event is empty. For this event alone replace the selector
commitments by independent uniform residues, retaining the bits but dropping these seeds.
This costs at most \(Jd_{K_T}\), since no preliminary checks of this session are used in the
event. Scheduling and other sessions up to this response, including their flags and releases,
are common continuations. In the replacement, the selector bits are independent fair even
given the entire public history through this answer. Fix the bad pattern. A pair with two bad
copies makes the event impossible. With one bad copy in each of \(k\) pairs, all those copies
must be selected for evaluation, with probability \(2^{-k}\), and \(k\ge J/2\) is necessary.
This proves~\eqref{eq:inspection}. The analysis neither replaces seeds needed for actual
inspection nor conditions on passing any check.

We can now defer signing on either side. In the comparison experiment the user reports
success exactly when the preliminary checks pass \emph{and} there exist a valid signing
input \((S,o_X)\) and a pad opening \((d_S,o_d)\) for \(J_d\). This existence condition
depends only on public data and makes sense even for later requests outside the original
support. At release the user computes the signature from the unique \(S,d_S\), without
receiver opening seeds. Up to the first discrepancy, passing the
preliminary checks guarantees that all inspected packages are good. Off the union
of~\eqref{eq:inspection}, a strict majority of good evaluations then forces precisely the
deferred signature. Thus the distance costs at most \(Q_B(Jd_{K_T}+2^{-J/2})\) by a union
bound on these events in the original experiment. Existence and uniqueness in this comparison
are mathematical rules, without any extraction assumption.

In the deferred experiment replace the \(u_r\) commitments for message and pad by independent
uniform residues, dropping their seeds. This costs at most \(Q_Bu_r d_{K_T}\), including the
joint law with the actual message and pad. The selector commitments, bits \emph{and}
their genuine seeds remain intact. In this last experiment no start, preliminary check or response uses the
hidden side or unreleased pads. Conditional on any classical history, the pads of unreleased
sessions are independent uniform even given the signer's remaining quantum systems. This
follows inductively because only release reads such pads and removes exactly that common set.

At release, even if the \(d_S\)'s were correlated by the signer, the XOR tapes are
independent uniform. Each position in either matching has the same public key, uniquely
determined \(S\), field and message. The ordered joint output law is identical in the two
worlds. Previously released sessions have no pads used in this step. Invalid releases and
actions before release also have the same law. This proves equality of views in the final
comparison.

For quantum memory one may retain a classical history register. At equal histories each fresh
classical draw tensored with the common residual state changes trace distance by at most its
total variation distance. Instruments, answer measurement, scheduling and retaining a
reference contract trace distance. Equivalently, couple equal classical draws and take
identical conditional quantum evolutions until a discrepancy. The event argument uses
classical answers measured once by the honest user. At a good string the triangle
inequality adds the costs for both sides. At a bad string the distance \emph{between
the two real worlds} is at most one, so we pay for that string only once. The URS is a
common classical register. Averaging with \(\mathbb E[\mathbf{1}_{\mathcal B^c}d_{\mathcal K}]\le\mathbb
E d_{\mathcal K}\) and applying~\eqref{eq:lhl-req} and~\eqref{eq:binding} gives the first line
of~\eqref{eq:blindness}. For the second line, \(2^{-1-31M/2}\le\eta^{12}/2\) and
\(\beta_P\le\eta^{31}\le Q_B(u_r+J)\eta^{12}\). This uses no computational switch,
postselection on success, or independence between the two key roles.

\medskip
\noindent\begin{minipage}{\linewidth}
\paragraph{Proof map for one-more unforgeability.}
We now change adversaries. The requester can put two addresses in superposition,
so the proof tracks their joint tape law. This determines the call channel
exactly and lets us analyze independent tapes while implementing one affine tape.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{.55\textwidth}@{}}
\toprule
Transition & Type & What changes \\
\midrule
Real to programmed & Signed gap & \(D_K\) switches every use of the array at once. \\
Programmed to \(A\) & TV to channel & Erase opposite transfers, then hide inactive commitments. \\
\(A\) to \(B\) & Signed bound & \(D_G\) interpolates all garblings with a statistical remainder. \\
\(B\) to output only & TV to channel & Hide the pad commitment; sample the signing tape directly. \\
Output only to \(\mathsf R\) & One-sided & The independent component gives \((31/32)p_{\mathrm{out}}\le p_{\mathsf R}\). \\
\(\mathsf R\) to \(\widehat{\mathsf R}\) & TV & After the old-tag bound with \(D_R\), reverse preparation. \\
\(\widehat{\mathsf R}\) to \(\mathsf S\) & Signed gap & \(D_S\) changes labels; the payoff can have either sign. \\
\(\mathsf S\) to \(\mathsf I\) & Signed gap & \(D_I\) encrypts records. The two cases use \(D_B\) and \(D_P\). \\
\bottomrule
\end{tabular}
\end{center}

The disclosure comparison (\S\ref{sec:symmetry}) returns to \(\mathsf S\):
appending conditional openings to changed marginals bounds a payoff, not a
new oracle. After accounting for nonnegative errors, \S\ref{sec:loss} combines
signed gaps. One label selects one test, not a sequence of executions.
\end{minipage}

\section{\texorpdfstring{F\kern.035em}{F}rom arbitrary requests to private evaluation}\label{sec:channels}

Fix clock bounds \(N,Q\ge1\) on issuers and calls for the proof only. The efficient
matching event stays fixed throughout these comparisons. Write \(p_0\) for its probability
in the real experiment. We preallocate honest keys in registration order. Disclosures
always reveal the full retained input and its seeds. The first issue is how to compare
answers without measuring a request.

\paragraph{Address blocks.}
For a density operator on address, target and any reference, let \(\rho_{xy}\) be the
target-reference block on addresses \(x,y\). An averaged call sends it to
\begin{equation}\label{eq:channel}
\mathbb E\, X_{F(x)}\rho_{xy}X_{F(y)}^\dagger,
\end{equation}
where \(X\) XORs the target only. Distinct augmented addresses are linearly independent over
\(\mathbb F_2\), so a fresh affine tape gives independent uniform coins on each distinct
pair. Thus the averaged channel is exactly that of independent tapes at all addresses. This
identity composes on adaptive histories since the tape is erased. Independent address tables
are an analysis device. Every endpoint with fixed-length fair coins can be executed with a
fresh affine tape.

If the per-address answer laws in two such tables have variation at most \(\xi\),
independently couple each address with mismatch probability at most \(\xi\). On a purified
input the output vector difference is at most twice the square root of the total input weight
on mismatched addresses by orthogonality of the retained address. That weight has expectation
at most \(\xi\). Pure-state trace distance is at most the norm difference (square and use
\(|1-\langle x,y\rangle|^2\ge0\) for unit vectors). Convexity and Cauchy--Schwarz bound the
averaged trace distance by \(2\sqrt{\xi}\). Telescope over calls at fixed persistent data,
then use Jensen when averaging any setup-dependent bound. We apply this only to fresh
per-call changes, never to persistent data conditional on an adaptively chosen key.

\paragraph{One setup change.}
Test \(D_K\) reads \(L\) ordinary decision pairs as \(\mathcal K=[C\mid y]\). It uses that
array \emph{everywhere}, including circuit constants, user-facing transfers, issuer
commitments, activation commitments, and disclosures. It runs the original answering algorithm
with locally sampled issuer keys and returns the \emph{complement} of the public matching win.
No witness for the array is needed. If the programmed win probability is \(p_L\), then
\[
 g(D_K)=(1-p_L)-(1-p_0)=p_0-p_L.
\]
This is one signed gap even if registration, exposure, and call predicates depend on the URS.
There is no conditioning on \(\mathcal B\) or on a good request. The proof never asks the
real-world statistical blindness theorem to hold in the programmed game.

Subsequent tests sample \((\mathcal K,v_T,e_T)\) \emph{locally}, independently of their
challenges. The simulated issuer runs the fixed scan of Lemma~\ref{lem:assignment}
reversibly on the full address to obtain the assigned \(m,p_S\) and all \(s_i\). It
uncomputes the workspace after XOR, never producing a measured list of requests.
The real signer never performs this step.

\paragraph{Changes at each legal address.}
Invalid or ineligible addresses always give failure. Define
\begin{equation}\label{eq:changes}
\begin{aligned}
B_1&=J(b_T+b_A),\qquad B_2=Ju_r(1+h),\\
B_3&=Ju_sh,\qquad B_4=b_S,\qquad
B_\Sigma=B_1+B_2+B_3+B_4 .
\end{aligned}
\end{equation}
\begin{enumerate}
\item Replace the opposite string of each \emph{selector} transfer by zeros. Given both
packages, their tapes and all inputs, these selector-transfer coins are fresh. The cost per
address is at most \(B_1 8^{-J}\). The selected side still carries the complete inspection
tape and the evaluation activation.
\item The \emph{evaluation} package in each pair now has no disclosed tape. Replace its
opposite receiver transfers by transfers of zero labels, keeping the selected labels. The
transfer randomness being changed has no other use. Even the activation uses only sender
labels and their commitment openings. Lemma~\ref{lem:assignment} costs at most \(B_2
8^{-J}\). Leave each inspected package and its disclosed tape entirely honest, including both
sides of every receiver transfer in that package.
\item In evaluation packages replace commitments to the \emph{inactive} private sender
vectors by independent draws from \(\mathsf{Dummy}_{\mathcal K}\), at cost at most
\(B_3\epsilon_P\) by~\eqref{eq:hiding}. Their seeds are no longer sent or used. At fixed
labels these seeds are independent. The active commitments and their openings stay consistent.
This change is made only after step 1. Hardwired constant sources have no such commitments.
\end{enumerate}

Call this endpoint \(A\). In particular the active vector openings will still be supplied to
the selector transfer. We next compare to endpoint \(B\) by a decision test \(D_G\) proved in
\S\ref{sec:garbling-proof}. At \(B\), compute the actual validation bit (always one for a
generated key and pad) and \emph{one} signature on \(p_S\oplus d_S\) for all evaluation
packages. For each such package independently follow these steps.

\begin{itemize}
\item Draw fresh independent fair active colors and uniform active vectors on \emph{all}
wires.
\item Publish the active rows of~\eqref{eq:gate} honestly using these colors and vectors, and
make all other triples independent uniform.
\item Publish active constants, transfer active labels on the assigned receiver sides and
zeros on the other sides, commit to active sender vectors at their physical colors with fresh
seeds, and put fresh \(\mathsf{Dummy}_{\mathcal K}\) commitments at the opposite colors.
\item Give output masks equal to the active output colors XOR the corresponding desired
output bits. Combine these sender activations with the honest inspection tapes
in~\eqref{eq:selector}, keeping opposite selector strings zero.
\end{itemize}

These steps need only the desired output and public data once the receiver sides have been
assigned. In particular opening an inspected tape reveals no input correlated with a private
sender wire of a different package. Every dependency between the two parts
of~\eqref{eq:selector} is retained. The public inputs in constant wires include \(J_d\).

Finally replace every entry of \(J_d\) by a fresh \(\mathsf{Dummy}_{\mathcal K}\) at cost at
most \(B_4\epsilon_P\) in total per address. At \(B\) the signing tape and \(d_S\) may be
fixed for this comparison, and \(o_d\) is no longer used. The validation output bit is kept
at one. The inspection generator uses the resulting public \(J_d\), never its opening. We can
now draw a fresh uniform signing tape directly since at a fixed address \(p_S\oplus d_S\) is
uniform. Denote the win probability here by \(p_{\mathrm{out}}\). Its answer algorithm needs
only the public data, assigned input and selection bits, the \emph{resulting signature}, and
fresh coins. It does not need any private signing information to encode that signature.

Combining the four statistical changes via~\eqref{eq:channel}, \(8^{-J}\le\eta^{12}\) and
\S\ref{sec:garbling-proof} gives
\begin{equation}\label{eq:output}
p_0\le g(D_K)+\tfrac{5}{4}g(D_G)+p_{\mathrm{out}}
              +2Q B_\Sigma\eta^6+(Q+1)\eta^3.
\end{equation}
At the fixed programmed key the bounds hold for every committed bit, including bits chosen
after seeing the key. We used \(\sqrt{B_j}\le B_j\), then averaged over setup. In
\(B_3,B_4\) each unit counts a full~\eqref{eq:signer-com} word with its \(J\) shares. We have
not replaced any secret opening that may later be disclosed at registration or corruption.

\section{One comparison for all coherent garblings}\label{sec:garbling-proof}

The simulated garbling must preserve interference between answers. We prove
\begin{equation}\label{eq:garbling}
p_A-p_B\le\tfrac{5}{4}g(D_G)+(Q+1)\eta^3.
\end{equation}
We first get the right law at each address, then vary the probability that two
addresses draw on the same randomness.

\subsection{A correlated function with correct marginals}\label{sec:slots}

One slot of fresh local coins and \(m_G=3Jg_c(1+h)\) decision samples specifies a
function on the entire address space. Within a slot we index by pair and wire. The
extracted selector determines which package to evaluate and which to inspect at the
given address. On eligible valid addresses
compute the true circuit using the assigned receiver bits, actual issuer input, fresh pad and
its openings. Generate inspection packages from independent tapes, and keep them
in~\eqref{eq:selector}. In the evaluation copy for each pair, use independent slot colors
\(\alpha_u\) and active vectors \(s_u^+\). If a wire value is \(b_u\), set its semantic mask
to \(\alpha_u\oplus b_u\). For fixed address these are fresh fair masks. The inactive vector
is interpreted as \(v+z_u\) for a fresh independent uniform slot offset \(z_u\) and the
unknown common decision secret \(v\). No actual inactive vector is required by any source
data after \S\ref{sec:channels}. Active rows, the selector payloads, selector encryptions,
inactive commitment replacements and remaining public fields use independent local tape
blocks as prescribed at \(A\).

For each of the three other physical rows of a gate and each symbol allocate a distinct
sample \((a_*,b_*)\), indexed by the two parent colors relative to their active colors. Let
\(S_0\) be the nonempty set of inactive parent \emph{occurrences}. Write their two vectors as
\(t_i+\mathbf{1}[i\in S_0]v\), where \(t_i\) is an offset or active vector. The target child
color is known. Each symbol has the form \(m_0+D_0v\), with \(D_0=0\) for a color or active
child. For an inactive vector coordinate at scaling \(2^b\) use \(D_0=2^b e_j^t\) and
\(m_0=2^b(z_{\mathrm{child}})_j\). We draw the nonpivot row uniformly and solve for the
first row in \(S_0\) as pivot by
\[
\sum_{i\in S_0}A_i+D_0=a_*^t .
\]
Publish \(A_1,A_2\) and \(b_*+A_1t_1+A_2t_2+m_0\). This needs no unknown secret and includes
repeated parent wires. Even unreachable physical rows are generated.

At a fixed address the pivot is a translation of an independent uniform row. In the genuine
case expansion yields exactly~\eqref{eq:gate} with fresh independent errors. In the uniform
case the last entry is independent uniform given the top rows and other structural choices.
The active rows, labels, commitments and output masks consequently have the single-address
law of \(A\) and \(B\) respectively. The inspection tape uses none of these challenge
samples. The same output word drives every evaluation copy.

The same decision secret serves many slots. To prove independence across slots,
fix all persistent keys and public controls. Across
\emph{all} addresses of one genuine slot replace the offsets conceptually by the independent
vectors \(v+z_u\). The expanded formula only uses these vectors, semantic wire values,
colors, top rows, errors and other local coins. Pivot rules depend on colors, wire roles and
coordinates, never on \(v\) or offsets. Indexing by role and relative parent colors uses the
same translated vector at that role across addresses. Thus conditional on \(v\) the law of
the entire slot function is independent of \(v\). In the uniform case the recipe makes no use
of \(v\). Disjoint slots give independent functions even across calls with the common
decision secret. Adaptive controls after earlier answers therefore have the same fresh-slot
law. We make no claim of address independence within a slot.

\subsection{Interpolation}\label{sec:interpolation}

We recover the independent-address experiment by interpolating in the probability
of a slot collision. The nodes are
\[
H_0=2^{\lceil\log Q^2\rceil},\quad D=32H_0,\quad
x_i=D^{-1}+(1-D^{-1})i^2/H_0\quad(0\le i\le Q).
\]
For one node \(i\) fixed for the entire execution, prepare \(D\) fresh independent slots per
call. With probability \(i^2/H_0\) use slot one everywhere. Otherwise select the slot by a
fresh affine binary map of the full augmented address to \(\log D\) bits. Distinct addresses
use the same slot with probability \(x_i\). At either challenge endpoint the call channel is
exactly
\begin{equation}\label{eq:mixture}
(1-x_i)\mathcal C+x_i\mathcal R,
\end{equation}
where \(\mathcal C\) is the independent-address channel and \(\mathcal R\) the
one-common-slot channel. Diagonal address blocks agree and off-diagonal blocks have this law
by~\eqref{eq:channel} and slot independence. All operations implement one clean XOR.

Replacing \(x_i\) formally by \(x\) makes each side's public win probability a polynomial of
degree at most \(Q\). Indeed, we retain classical histories in orthogonal records with
subnormalized branches. Each call is affine on the direct sum, stopped branches use identities, and
intervening actions, disclosures, adaptive measurements and the final effect are linear.
Induction gives the degree bound without normalizing on a history. At zero the difference is
exactly \(p_A-p_B\).

For the Lagrange coefficients \(w_i=\prod_{j\ne i}(-x_j)/(x_i-x_j)\), which reproduce the
value at zero by uniqueness of a polynomial on \(Q+1\) points, put
\(\theta_0=H_0/(D-1)\le1/31\). The nodes are proportional to \(i^2+\theta_0\). Cancelling
factors, using \((j-i)(j+i)=j^2-i^2\), gives
\[
w_0=\prod_{j=1}^Q(1+\theta_0/j^2),\qquad
\frac{|w_i|}{w_0}=\frac{\theta_0}{i^2+\theta_0}
             \frac{2(Q!)^2}{(Q-i)!(Q+i)!}\quad(i>0).
\]
The factorial ratio without 2 is at most one. Integral comparison gives
\(\sum_{j\ge1}j^{-2}\le2\). Using \(e^z\le1/(1-z)\) for \(0\le z<1\),
\[
 \sum_i|w_i|\le e^{2\theta_0}(1+4\theta_0)
 \le \frac{31}{29}\frac{35}{31}=\frac{35}{29}<\frac{5}{4}.
\]
All rational products have polynomial bit lengths. Put \(T_G=2^{3h+1}\). Test \(D_G\)
allocates \(\lfloor 4T_G|w_i|/5\rfloor\) of these \(T_G\) equiprobable labels to node \(i\),
using \(3h+1\) fair bits. It outputs the win for positive weight, its complement for negative
weight, and zero on leftover labels. If \(g_i\) is the node's win gap, its signed coefficient
in \((5/4)g(D_G)\) is within \(5/(4T_G)<\eta^3\) of \(w_i\). Since \(|g_i|\le1\), summing
gives~\eqref{eq:garbling}. This choice changes the actual random test and its normalization
together; no inequality replaces a signed gap by a smaller multiple. Correlations internal to
a uniform slot at positive nodes never have to be simulated from output bytes alone.

\section{The finite table and old tags}\label{sec:table}

Interpolation let us evaluate a signed difference. We now need only an upper
bound on a probability, so we can afford to keep a finite table even when two
addresses sometimes choose the same slot.

\subsection{A one-sided change}\label{sec:one-sided}

In the output-only experiment preallocate \(F=NQD\) independent preparations, indexed by call
number, issuer number and slot in that order. Even unused and never-registered positions are
included. Each issuer uses its own honest key. For each call use a fresh affine slot index on
the entire address as in \S\ref{sec:garbling-proof}, with no common-slot override. Each legal
address uses the preparation for this call, issuer and slot, completed
by~\eqref{eq:signature} on the assigned message and public field. Encode the answer as at
\(p_{\mathrm{out}}\) using independent fresh auxiliary coins per issuer and slot for that
call. Failure is unchanged. Only one preparation is read on any address. No later disclosure
includes a preparation or these auxiliary coins.

Conditional on persistent keys, the per-address law is unchanged, with fresh rows of the
table independent across calls. At two distinct addresses selecting distinct slots one gets
independent answers. Selecting a common slot uses the law with that one slot and independent
preparations across issuers. Diagonals agree. By~\eqref{eq:channel} the channel is a mixture
as in~\eqref{eq:mixture} with \(x=1/D\). Equivalently sample the mixture anew each call,
including padding with identities after stopping. With probability
\((1-1/D)^Q\ge1-Q/D\ge31/32\) all calls use independent-address channels. The matching
predicate only uses real call indices. By nonnegativity of its probability,
\begin{equation}\label{eq:table}
\tfrac{31}{32}p_{\mathrm{out}}\le p_{\mathsf R},
\end{equation}
where \(\mathsf R\) denotes this table experiment. We do not use this one-sided inequality on
signed gaps. Preallocation only affects the reduction.

\subsection{Classifying a win}\label{sec:classification}

Order filtered outputs canonically. Call a tag old if it equals the tag of \emph{any} table
position, even of a different issuer or a position never used. Call other tags fresh. On a
win with at least one fresh tag, select the first such output. Let \(W_f\) be this event,
\(M_f\) its intersection with at least one of the tests~\eqref{eq:outer} being false for the
selected output under the actual retained key, and put
\[
\Phi=\mathbf{1}_{W_f}-2\mathbf{1}_{M_f}.
\]
On remaining wins all tags are old, event \(W_o\). These rules use no measurement of
addresses.

One test \(D_R\) handles both kinds of win with private responses as in~\eqref{eq:private}.
Each issuer's \(H,c_0,C_0,C_D,A,u_*\) occupy disjoint decision column blocks. The test
simulates \(\mathsf R\) knowing all masks and issuer secrets. On \(M_f\), at the first failed outer index use the submitted
\(x_k\) in~\eqref{eq:reject}. This gives the nonzero relation \((\rho,-1)\) on \(A,u_*\). On
\(W_o\) perform the following comparisons, stopping at the first applicable selection.

\begin{itemize}
\item Assign each output to the \emph{first} table position with its tag. If the issuers
differ, subtract~\eqref{eq:tag} on their two disjoint blocks. The coefficients of the two
\(c_0\)'s ensure nonzero. For the same issuer, if \((r_0,d_t)\) differs, subtraction gives a
nonzero relation on \((C_0,C_D)\). If these agree but \((r,o)\) differs,~\eqref{eq:tag} and
\S\ref{sec:record} give a nonzero relation on \(H\). From now on all these data agree with
the assigned position.
\item If an assignment is ineligible at its call, including a nonexistent call, select the
first such output. Compare its raw field prefix openings with the stored bank points at those
positions and sides. A difference gives a nonzero relation on \(H\). The probability of all
exact equalities is upper-bounded in \S\ref{sec:guesses}.
\item Otherwise a win implies two distinct outputs assigned to the same call, or the
assignment itself would be a matching. Select the first such pair. For different preparations
take the first required bank opening from each. For the same preparation, if \(\gamma\)'s
differ take both sides of their first differing position. If \(\gamma\)'s agree, then \(I,m\)
are identical. Different \(Z\)'s with the same digest give a nonzero binary difference on
\(H\) by \S\ref{sec:record}. Equal \(Z\)'s require distinct encodings of at least one opening
and hence a nonzero difference on \(H\).
\item When two openings were selected, compare each to its stored point. Any difference gives
a nonzero relation on \(H\). The remaining case requires two exact points.
\end{itemize}

The norm of a tag relation is at most \(2\sqrt{1+(\Lambda V)^2+h}\le U_0\) since each \(r_0\)
lies in \(\mathcal X_B\). Hash differences have norm at most \(\sqrt l\le U_0\). The failed
outer relation has norm at most \(U_0/2+1\le U_0\). All choices preceding a private point
comparison use only the classical output list, public preparation bodies, eligibility
information and public data. If an earlier comparison to a hidden point could determine a
later choice, select the entire comparison list first. No such choice needs the decision
responses.

\subsection{Exact guesses on a coherent call}\label{sec:guesses}

A fresh bank point \(z\) is uniform on \(\{0,1\}^l\). At fixed \(H\), conditional on its
image it is uniform on its fiber. Other bank points are independent conditional on their
separate images. On any component of a computation that uses this point only through its
image, the probability of a single specified parsed guess equaling the point, averaged over
the image, is at most \(2^{h-l}=\eta^7\). Indeed for a fixed image the effects for disjoint
guesses sum to at most identity, and the state is independent of the point within the fiber.
Divide by the fiber size and average, with at most \(2^h\) images. This works also for a
subnormalized state of squared norm at most one, with an option to make no guess. The guess
may be selected using the entire public table and output. Equality to a stored point is
tested \emph{after} making the guess.

For a fixed ineligible preparation and fixed proposed field \(I\), condition on histories up
to the scheduled call. Its bank was sampled independently of all earlier actions given
persistent keys. On histories where eligible there is no event to bound. At the call split
the address space into at most \(r_I+1\) orthogonal parts. The part not using this
preparation misses the first required field opening. For all other addresses split by the
first bit of the actual field different from \(I\). Such a bit exists by ineligibility. Its
required opening is absent on that part. A stopped or unregistered call uses only the first
part. These projections use only the address, public validity, eligibility, issuer, slot map
and public data.

Purify the computation, retaining inaccessible copies of classical histories. For a fixed
table and a fixed final event project the terminal vectors from the parts onto this event.
Their sum has squared norm at most the number of parts times the sum of their squared norms,
by Cauchy--Schwarz. For each summand keep only the event of the indicated correct parsed
guess. This enlargement can be made for each fixed hidden point in the final classical output
space. The net XOR on that part uses the omitted point only through its image, including
through~\eqref{eq:tag}, the body and the completed signature. The encoding receives no
additional private bank data. Later calls and disclosures never use this point. The preceding
fiber bound therefore applies to each summand. Conditioning on earlier histories here does
not condition on this fresh bank. One can average those histories with their original
weights, using zero for inapplicable branches. Summing over positions and possible public
fields costs at most \(F(r_I+1)^2 2^{r_I}\eta^7\). This summation is only in the analysis.

For a pair fix two distinct positions including side, indexed by preparation and bank bit,
from the same call, in canonical order. Consider only different preparations or complementary
positions of one preparation. No address uses both. Split the address space into the part
requiring the first point and its orthogonal complement. The first part omits the second
point and the second part omits the first. The selection rule for a required point uses only
public images, prepared bodies, assigned message and address controls. In particular \(Z\)
and \(\gamma\) need no private point beyond the images. The same squared norm argument
with two parts now applies to the two parsed candidates in this fixed order. The cost per pair is at most
\(4\eta^7\). For \(U_b=2\kappa F\) possible positions this costs at most \(2U_b^2\eta^7\).
This treatment permits collisions between different table labels or banks. It never
conditions on their absence.

Consequently the missed selection probability on \(W_o\) is at most
\[
e_o=\big(F(r_I+1)^2 2^{r_I}+2U_b^2\big)\eta^7 .
\]
Since \(\Pr[W_o]+2\Pr[M_f]\le 2(\Pr[W_o]+\Pr[M_f])\), equation~\eqref{eq:private} gives
\begin{equation}\label{eq:old}
\lambda p_{\mathsf R}\le2g(D_R)+\lambda\mathbb E_{\mathsf R}\Phi+2\lambda e_o .
\end{equation}
No address projection is implemented by the test.

\section{\texorpdfstring{F\kern.035em}{F}resh tags and adaptive disclosures}\label{sec:fresh}

The remaining payoff can have either sign. We pair histories that agree on
every disclosure, although the output list determines the target issuer only
at the end.

\subsection{Reverse the sampling order}\label{sec:reverse}

Define \(\widehat{\mathsf R}\) by first changing \(C_0,U\) at each issuer to independent
\(\mathrm{TG}(d),\mathrm{TG}(l)\), keeping the lifts private to the comparison. Generate each
bank as usual, choose uniform tag \(t\) and field \(\tau\), and choose independent uniform
\(a_k\). The extended \(U\) lift opens \(M_g(t,\tau)\) at \(a_k-u_k\) for each \(r_k\).
The \(C_0\) lift comes \emph{last}: we open~\eqref{eq:tag} at \(G t-c_0-C_Dd_t\) only
after hashing the actual \(r,o\). The law for \(b_k,y_k\) and all outer solutions is unchanged.

In the forward game first change the two public matrices, costing \(2Nh\eta^3\). Next
reverse~\eqref{eq:tag} conditional on \(o,r\), giving an independent \(t\) before choosing
the \(r_k\)'s, with \(r_0\) sampled last. Only then reverse the equations for \(a_k\) at
fixed \(t,\tau\). By \S\ref{sec:sampling} each reversal costs at most \(3\eta^3\) on average.
The prefix of \(U\) gives the syndrome estimate even if other columns depend on generated
data. The resulting total distance including all retained keys and preparations is at most
\begin{equation}\label{eq:reversal}
e_R=(2Nh+3F(\nu+1))\eta^3 .
\end{equation}
Identical table data give identical net XORs on the whole input space. The private sampler
lifts are never returned.

\subsection{Change the labels}\label{sec:labels}

In experiment \(\mathsf S\) draw one common uniform \(v\in\mathbb Z_P^n\). For each
preparation and \(k\) use independent fresh \(e_0,e_1\gets\chi\) and
\begin{equation}\label{eq:paired}
b_k=v^ta_k+e_0-e_1,\qquad y_k=s^ta_k+j b_k+e_j .
\end{equation}
The retained key and all outer equations are valid. Test \(D_S\) takes one fresh pair
\((a_k,B_k)\) from the decision input for each such position. For \(j=0\) take local \(e_0\)
and \(b_k=B_k+e_0\). For \(j=1\) take local \(e_1\) and \(b_k=B_k-e_1\). Compute \(y_k\) with
that local error. On LWE, symmetry supplies the missing error with precisely the sign
in~\eqref{eq:paired}. Uniform responses give independent uniform \(b_k\) even given the local
error. The test can calculate \(\Phi\) from the table, actual retained keys and outputs. It
returns one with probability \((1-\Phi)/2\). By~\eqref{eq:reversal} and the range \([-1,1]\),
\begin{equation}\label{eq:switch}
\mathbb E_{\mathsf R}\Phi\le
       2g(D_S)+\mathbb E_{\mathsf S}\Phi+2e_R.
\end{equation}
\subsection{Symmetry for the selected undisclosed issuer}\label{sec:symmetry}

Write \(\mathcal P\) for the event \(W_f\) with
\begin{equation}\label{eq:alignment}
|b_k^*-v^t a_k^*|_P\le 2E\qquad(1\le k\le \nu),
\end{equation}
using the selected output's public fields or recomputations. We prove
\begin{equation}\label{eq:symmetry}
 \begin{aligned}
 \mathbb E_{\mathsf S}\Phi&\le\Pr_{\mathsf S}[\mathcal P]+3e_{\mathrm{sym}},
 \\
 e_{\mathrm{sym}}&=(F\nu+N(h+1)^2)\eta^3+Nb_X\eta^{12}.
\end{aligned}
\end{equation}
For analysis replace every outer \(x_k\) by the uniform bounded-solution law at total cost
\(F\nu\eta^3\) by~\eqref{eq:sampler}. It now depends only on the public instance, with any
common default on empty fibers in later comparisons. The honest \(S\) passes its validity
test. The output-only generator needs no further validity check. At this stage the outer
masks and the seeds for \(J_X\) are used beyond their public images only at disclosure. To
compare distributions, defer drawing them to the first disclosure by the exact honest
conditional distribution given the public data and retained \((s,j)\), caching for repeats.
This conditional law need not be efficiently samplable. On a zero-mass fiber, disclosure
returns a fixed dummy string and still marks the handle as disclosed. The default on an
empty outer solution set is the all-zero vector. The public encoding algorithm of \S\ref{sec:channels} is defined
on these fixed-length strings even if they fail verification.

Fix the programmed \(\mathcal K,v_T,e_T\) and all \((s,j)\). Compare the \emph{marginal} law
of the representations and \(J_X\) to independent uniform representations and independent
draws from \(\mathsf{Dummy}_{\mathcal K}\) for the entries of \(J_X\). First retain the masks
but marginalize the opening seeds; the actual bits of \(S\) are then fixed, and
Lemma~\ref{lem:hiding} bounds this first change by \(Nb_X\epsilon_P\le Nb_X\eta^{12}\). Next
drop the masks and apply the representation estimate of \S\ref{sec:lifts} at the uniform
bases, costing \(N(h+1)^2\eta^3\). The reference law may depend on the entire URS and its
witness, but does not depend on any \((s,j)\) or outer mask. For clarity let \(Y\) denote the
public representations and \(J_X\), and \(Z_X\) the retained masks and commitment seeds. For
fixed base, programmed array, and \((s,j)\), let \(K(z\mid Y)\) be the \emph{original}
conditional law of \(Z_X\). If \(P\) is the true marginal and \(P'\) the comparison marginal,
then
\[
 \operatorname{TV}\bigl(P(Y)K(z\mid Y),\,P'(Y)K(z\mid Y)\bigr)
 =\operatorname{TV}(P,P')
\]
by summing over \(z\), including at points where the kernel was completed by a default. Append
these kernels privately for all handles or invoke them lazily at disclosure; in either case
subsequent adaptive use is a common channel. The independent dummy seeds used to sample \(P'\)
are discarded. In particular we do not assert that a disclosed seed is independent of its
commitment. All other issuer data, \(v\), both tapes in~\eqref{eq:paired}, and the classical
and quantum interaction can be generated by the indicated common continuations. The total
error is \(e_{\mathrm{sym}}\). In the ideal comparison the public representations and \(J_X\)
are independent of the hidden pair.

We now exploit the fact that this particular issuer was never disclosed. Fix \(v\).
On a classical history with \(W_f\), change just the selected target's pair by
\begin{equation}\label{eq:involution}
(s,j)\mapsto(s+(2j-1)v,\ 1-j).
\end{equation}
Leave both errors of~\eqref{eq:paired}, all public matrices and all other randomness fixed.
For \(j=0\) the other expression is \((s-v)^ta_k+b_k+e_1=s^ta_k+e_0\), and conversely by
inversion. Thus every prepared body, solution set and sampled solution is the same, and every
later completed answer agrees \emph{on the entire address space}. For precision, sample the
public solution law by a common random index for a given ordered solution set, and the
disclosure kernel by common coins for equal arguments. Empty solution sets have the same
default. The target is never disclosed on this history. Other disclosures coincide, and every
prescribed classical transition and final measurement has identical probability. Indeed along
such a history the initial requester state, oracle matrices and conditional operations agree
inductively. This argument compares probabilities of complete histories without cloning an
intermediate quantum state. It also covers a target selected after many disclosures. The
first fresh output and the public matching predicate agree. Pair the history with this same
history at the transformed latent data, extending by identity off \(W_f\). This is measure
preserving since~\eqref{eq:involution} is involutive on a uniform pair and the history
weights agree.

If both pairs pass all of~\eqref{eq:outer} on the selected output, subtracting their
predictions gives~\eqref{eq:alignment}. Off \(\mathcal P\) the sum of the paired payoffs is
therefore at most zero. On \(\mathcal P\) each payoff is at most one. This proves the desired
expectation bound in the ideal comparison. Returning to \(\mathsf S\) costs
\(2e_{\mathrm{sym}}\) for the signed payoff and \(e_{\mathrm{sym}}\) for the event. This
proves~\eqref{eq:symmetry}. In particular there is no guess of a handle and no
challenge-dependent key to disclose.

\section{Programming the complete table and checking one equation}\label{sec:programming}

Suppose \(1\le F\le2^h\), with the other case covered in \S\ref{sec:loss}. In \(\mathsf S\)
all tags can be sampled before any other preparation data by \S\ref{sec:reverse}. For
\emph{each} issuer build the tree of \S\ref{sec:record} on the \emph{same complete list} of
\(F\) tags in table order, using that issuer's \(H\). Padding repeats the first tag.
Each table entry's record \(\pi\) comes from its own issuer's tree and includes all wire values.
These calculations are invisible in \(\mathsf S\). A selected fresh tag differs from every
leaf of every tree. This includes unused and padding positions.

\subsection{Insert the encrypted fields}\label{sec:fields}

In \(\mathsf I\) choose a fresh global uniform \(\theta\) independent of \(v\). Replace
uniform fields by~\eqref{eq:encrypted} with independent uniform top rows and errors, keeping
the public inner matrices uniform. Test \(D_I\) generates \(v\) locally and uses \(b_\pi\)
fresh challenge rows per table position, adding \(\Delta\pi\) to the responses. It never
needs \(\theta\). Given all trees and tags the uniform responses remain uniform after these
translations. Returning the complement of \(\mathcal P\) gives
\begin{equation}\label{eq:encryption}
\Pr_{\mathsf S}[\mathcal P]
    =g(D_I)+\Pr_{\mathsf I}[\mathcal P].
\end{equation}
On the selected fresh output let \(f^*=1\) mean that \emph{all} local tests on \(t^*,\tau^*\)
are true under \(\theta\) and the selected issuer's actual root. Test \(D_B\) uses disjoint
decision column blocks for all \(H\)'s, keeping responses private. It generates both
\(v,\theta\) locally. On \(\mathcal P,f^*=1\) the equations imply an actual path to the root.
Compare with the prepared or default path at the submitted directions. At height zero the
tags differ. At the first common value, the ordered child words differ since the directions
are the same. Their zero-padded difference is a nonzero relation on the target \(H\) of norm
at most \(\sqrt{2h}\le U_0\). All uses of \(H\), including bank and digest hashing, required
only its top columns. By~\eqref{eq:private},
\begin{equation}\label{eq:tree}
\lambda\Pr_{\mathsf I}[\mathcal P,f^*=1]\le g(D_B).
\end{equation}
\subsection{Complementary case and simultaneous offsets}\label{sec:offsets}

Test \(D_P\) generates the common tag list, all hash matrices, trees and \(\theta\) locally.
For each issuer take \(U,(u_k)_{k=1}^\nu\) from disjoint challenge blocks, denoting the
private responses by a row \(B_U\) and scalars \(B_{u_k}\). Withhold \emph{all} these
responses during simulation. Replace the uniform inner matrices by \S\ref{sec:lifts}
representations under the issuer's \(U\) of \([\theta]\) and its own root. The masks are
private and never disclosed. All outer masks, signing inputs, commitment openings and \(C_0\)
lifts are available.

Generate~\eqref{eq:encrypted} locally. For the \(\nu\) labels per preparation take fresh
decision pairs and use the rule of \(D_S\), sharing the challenge secret with the withheld
blocks. Every prepared local test is true, hence each \(M_g\) has a lift by~\eqref{eq:lift}.
\(\mathrm{Open}\) \(r_k\) at \(a_k-u_k\) with this lift. \(\mathrm{Open}\) \(r_0\) last
for~\eqref{eq:tag} using \(C_0\). Generate outer solutions with the retained key. This
requires no \(v\) and all lifts are deterministically bounded.

Compare the LWE endpoint to \(\mathsf I\), conceptually fixing \(v\) and retaining
\(\theta\).

\begin{enumerate}
\item To undo the \(r_k\) reversals for \(k\ge1\) at fixed tags and fields, draw from
\(\mathrm{Free}\), compute \(a_k\) forward and follow~\eqref{eq:paired}. \(\mathrm{Open}\)
\(r_0\) last as before. By \S\ref{sec:sampling} this costs at most \(3F\nu\eta^3\). The
prefix lifts of \(U\) now have no use.
\item Change each \(U\) to uniform, cost \(Nh\eta^3\). Replace the independent uniform inner
matrices by the representations above, cost \(2Nh(h+1)\eta^3\). The list, \(H\)'s, roots and
\(\theta\) are independent of \(U\). At this step the continuation uses only the
representations. The estimate from \S\ref{sec:lifts} is for their marginal, with no old
prefix lift in the comparison.
\item In the programmed game include the new masks with their actual conditional law,
equivalently keep the randomness that produced them. Reverse the free \(r_k\)'s again, now
using the full lifts, at cost \(3F\nu\eta^3\). The uniform prefix \(U\) suffices for the
low-bit estimate even with dependent suffixes and the masks present. Conditional on \(v\),
the fresh challenge pairs and local errors have precisely the law of~\eqref{eq:paired} after
this reversal.
\end{enumerate}

Thus the distance, including variables needed for~\eqref{eq:alignment} and \(f^*\) but
excluding all reserved responses, costs
\begin{equation}\label{eq:programming}
e_P=(6F\nu+Nh+2Nh(h+1))\eta^3.
\end{equation}
The final event uses the represented bits and the roots. It does not require preserving a
sampler lift across a marginal comparison.

\paragraph{Decision rule.}
The test requires \(W_f\) and \(f^*=0\). It finds the first failed equation \(g\) by decoding
the submitted record with the local secret and applies~\eqref{eq:reject} to each submitted \(r_k^*\) for
\(k=(g,r')\). Thus \(a_k^*=u_k+U\rho_k\) with \(\|(\rho_k,1)\|\le U_0\). Return one if at
least \(p/2\) of the following \(p\) inequalities hold.
\begin{equation}\label{eq:residual}
|b_k^*-B_{u_k}-B_U\rho_k|_P\le T_0 .
\end{equation}
The algorithm never needs to evaluate~\eqref{eq:alignment}.

In the LWE case fix \(v\), all selection data, and the execution except the reserved errors.
On~\eqref{eq:alignment} the centered residual before these errors is at most \(2E\). Each
extra combination has variance at most \(8nU_0^2\). Thus each row fails with probability at
most \(1/32\) by~\eqref{eq:parameters}. The same \(B_U\) is used in every test. Markov's
inequality on the \emph{number} of failures gives failure probability at most \(2/32\), hence
acceptance at least \(\lambda\). The selected equation and all its vectors were fixed before
reading the reserved responses.

Under uniform, fix the entire simulation and \(B_U\). The \(p\) selected \(B_{u_k}\)'s are
independent uniform, including after choosing the issuer, equation and submitted values.
By~\eqref{eq:width} a row passes with probability at most \(1/64\). A union bound over
subsets of size \(p/2\) gives at most \(2^p64^{-p/2}=2^{-2p}=\eta^4\). Hence
\begin{equation}\label{eq:group}
 \begin{aligned}
 g(D_P)&\ge\lambda\big(\Pr_{\mathsf I}[\mathcal P,f^*=0]-e_P\big)-\eta^4,\\
 \lambda\Pr_{\mathsf I}[\mathcal P,f^*=0]&\le g(D_P)+\lambda e_P+\eta^4.
\end{aligned}
\end{equation}
Separate outer equations ensure that paired success in \S\ref{sec:fresh} implies alignment on
\emph{every} row of the selected group. No sampling or guess of a failed equation appears in
this argument.

\section{Single execution and exact loss}\label{sec:loss}

The signed decision gaps must retain their coefficients. Only the nonnegative
errors can be rounded up together. Write \(\alpha=(31/32)\lambda=465/512\) and
define the integer budget
\begin{equation}\label{eq:budget}
\begin{aligned}
 C_{\mathrm{err}}={}&1+2Q B_\Sigma+(Q+1)+2\big(F(r_I+1)^2+2U_b^2\big)\\
 &+2\big(2Nh+3F(\nu+1)\big)\\
 &+3\big(F\nu+N(h+1)^2+Nb_X\big)\\
 &+\big(6F\nu+Nh+2Nh(h+1)+1\big).
\end{aligned}
\end{equation}
All quantities are computable from public lengths and clock bounds. For \(F\le2^h\),
multiply~\eqref{eq:output} by \(\alpha\). The term \(\alpha p_{\mathrm{out}}\) is at most
\(\lambda p_{\mathsf R}\) by~\eqref{eq:table}. Applying~\eqref{eq:old},
then~\eqref{eq:switch},~\eqref{eq:symmetry},~\eqref{eq:encryption},~\eqref{eq:tree}
and~\eqref{eq:group}, in that order, gives
\begin{equation}\label{eq:combined}
\begin{aligned}
 \alpha p_0\le{}&\alpha\big(g(D_K)+\tfrac{5}{4}g(D_G)\big)+2g(D_R)\\
          &+2\lambda g(D_S)+\lambda g(D_I)+g(D_B)+g(D_P)+C_{\mathrm{err}}\eta^3 .
\end{aligned}
\end{equation}
In detail,~\eqref{eq:old} leaves \(\lambda\mathbb E_{\mathsf R}\Phi\), which costs \(2\lambda
g(D_S)\) plus the payoff in \(\mathsf S\) times \(\lambda\) and its statistical charge.
After~\eqref{eq:symmetry} and~\eqref{eq:encryption} the event to bound is
\(\lambda\Pr_{\mathsf I}[\mathcal P]\), exactly the sum of the left sides in~\eqref{eq:tree}
and~\eqref{eq:group}. Before absorption, the nonnegative errors sum to at most
\[
 \alpha\big(2QB_\Sigma\eta^6+(Q+1)\eta^3\big)+2\lambda e_o+2\lambda e_R
 +3\lambda e_{\mathrm{sym}}+\lambda e_P+\eta^4.
\]
Using \(2^{r_I}\eta^7\le\eta^3\) and bounding higher powers by \(\eta^3\) gives
the budget in~\eqref{eq:budget}. No signed gap was enlarged by rounding its coefficient.

For \(c\) fresh ordinary decision samples define \(D_*(c)\) to accept unless there exists a
zero top column with response of centered magnitude greater than \(E\). Genuine acceptance is
one. Under uniform the excluded event per row has probability
\(p_*=\eta(1-(2E+1)/P)\ge\eta/2\). Independence and \((1-p_*)^{-c}\ge1+cp_*\) imply
\begin{equation}\label{eq:reserve}
g(D_*(c))\ge\frac{c\eta}{2+c\eta}.
\end{equation}
With \(c=C_{\mathrm{err}}\), the reserve alone suffices when \(c\eta>1\), since
\(p_0\le1\le3g(D_*(c))\). This covers \(F>2^h\) because \(c\ge F\). Otherwise
\[
c\eta^3\le3\eta^2 g(D_*(c))\le\tfrac18 g(D_*(c))
\]
since \(h\ge1536\).

\paragraph{One decision input and one choice.}
When \(c\eta\le1\), pick a uniform 20-bit label and execute only the indicated
test. Each gap coefficient in~\eqref{eq:combined}, including \(1/8\) for the
reserve after absorption, is multiplied by \(228\cdot512=116736\) to count
labels. Unused labels return zero.

\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcrll@{}}
\toprule
Test & Coefficient & Labels & Output rule & Decision pairs \\
\midrule
\(D_K\) & \(\alpha\) & 106020 & Complement of the matching win & \(L\) \\
\(D_G\) & \(5\alpha/4\) & 132525 & Signed interpolation node or zero & \(QD\,3Jg_c(1+h)\) \\
\(D_R\) & \(2\) & 233472 & One relation from the actual table & \(N(2l+d+h+2)\) \\
\(D_S\) & \(2\lambda\) & 218880 & Coin of mean \((1-\Phi)/2\) & \(F\nu\) \\
\(D_I\) & \(\lambda\) & 109440 & Complement of \(\mathcal P\) & \(Fb_\pi\) \\
\(D_B\) & \(1\) & 116736 & One tree relation & \(Nl\) \\
\(D_P\) & \(1\) & 116736 & At least half pass~\eqref{eq:residual} & \(N(l+\nu)+F\nu\) \\
\(D_*\) & \(1/8\) & 14592 & Bounded-error reserve & \(C_{\mathrm{err}}\) \\
Unused & --- & 175 & Zero & \(0\) \\
\bottomrule
\end{tabular}
\end{center}

One input of the maximum length in the last column suffices, with each test reading a prefix.
For example, the \(D_R\) width counts \(l+1+d+h+l+1\) columns per issuer, and \(D_G\) uses
\(QD\) slots with three nonactive rows per gate symbol in each of \(J\) evaluations. The
optional discarded runs in \S\ref{sec:result} need no challenge samples. All later tests
apart from the reserve use a freshly generated local programmed array, never the \(D_K\)
challenge. The first eight counts sum to \(1048401\), leaving 175 unused labels out of
\(2^{20}=1048576\). Therefore
\begin{equation}\label{eq:exact}
1048576\,g(\mathcal D)\ge 116736\alpha\,p_0=106020\,p_0.
\end{equation}
Together with the large-clock branch, this proves~\eqref{eq:main} with
\(1048576/106020=262144/26505<9.891\) and zero additive term. No test needs to determine
which endpoint it was given. Intermediate statistical terms were absorbed using the actual
unconditioned LWE law of \S\ref{sec:parameters}; a conditioned decision problem excluding
zero columns would need a different justification.

The slot count \(D\) in \S\ref{sec:garbling-proof} is distinct from the digit matrix
in \S\ref{sec:lifts}. All public lengths, counting tables, unrolled circuits,
virtual paths, signed weights, simulations, and final tests take polynomial time in \(n\) and
the requester clock. Controlled scans of the finite table suffice. The all-address coupling,
projections, exact conditional distributions for disclosures, sum over all fields, and
deferred signing rule are analytical only. The honest user has a classical port and
releases are balanced. The requester has the full fresh-tape XOR interface of
\S\ref{sec:experiments}, with classical disclosures and no access to old tapes.

\section{\texorpdfstring{T\kern.045em}{T}wo-matrix variant and shared-key audit}\label{sec:twomatrix}

Separating the public arrays doubles the setup length. It does not double
the cost of the setup switch in advantage.

\begin{corollary}[Two independently sampled uniform matrices]\label{cor:twomatrix}
Publishing \(2LM\) independent fair bits as two independent uniform arrays
\(K_T=[C_T\mid y_T]\) and \(K_P=[C_P\mid y_P]\) of dimensions \(L\times(n+1)\) also
satisfies~\eqref{eq:main} and~\eqref{eq:blindness}.
\end{corollary}

\begin{proof}
The two roles separate at the level of the public inputs. The array \(K_T\) serves
\S\ref{sec:transfers}, including all transfers, and \(K_P\) serves
\S\ref{sec:signer-com}, including every opening check and \(\mathsf{Dummy}_{K_P}\) draw.
The circuit sizes now account for both arrays wherever needed. The
setup test \(D_K\) consumes \emph{one} decision-LWE instance with \(2L\) rows, split
consecutively into \(K_T\) and \(K_P\). On uniform input these are independent uniform
arrays. In the programmed game both arrays have independent top rows and errors and \emph{one
common} secret \(v_T\); every subsequent test generates this exact joint law locally.
Lemmas~\ref{lem:assignment} and~\ref{lem:hiding} are pointwise at fixed witnesses and require
no independence between the two arrays, while the real-world proof of~\eqref{eq:blindness}
uses only the two marginal bounds~\eqref{eq:lhl-req} and~\eqref{eq:binding}. The only change
to the decision-pair column of \S\ref{sec:loss}, apart from updated circuit sizes, is \(2L\)
pairs for \(D_K\).
\end{proof}

The single-array construction of Theorem~\ref{thm:main} halves the URS length relative to
Corollary~\ref{cor:twomatrix}. The table below summarizes every use of the shared public
array and private resources before and after the setup switch.

\begin{center}
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.20\textwidth} >{\raggedright\arraybackslash}p{0.34\textwidth} >{\raggedright\arraybackslash}p{0.38\textwidth} @{}}
\toprule
Resource & Real-world use & Status after the setup switch \\
\midrule
Requests \(c,c^{\mathrm{sel}}\) & Equation~\eqref{eq:lhl-req} hides each bit on average & Total reversible assignment by Lemma~\ref{lem:assignment}, including unopened addresses \\
\(J_X\) and seeds \(o_X\) & Lemma~\ref{lem:binding} fixes the signing string \(S\) per public key & Seeds stay live through real disclosures; \S\ref{sec:symmetry} changes the marginal then appends the exact conditional disclosure kernel \\
\(J_d\) and seeds \(o_d\) & Fixes one signer pad across all good copies of a response & Replaced only after garbling simulation; public constants and inspection copies use the replacement bytes \\
Physical sender labels & Activation fixes one checked vector per transmitted color & Inactive commitment replaced only after its tape is hidden; active opening stays authentic \\
Selector transfer & Carries one inspection tape and the opposite activation & Opposite payload erased first using fresh independent selector-transfer coins \\
Evaluation copy & Honest input sources shared by validation and signing & No tape disclosed after selector step; opposite receiver labels erased before pivot calculation \\
Inspection copy & Exact regeneration enforces the majority bound~\eqref{eq:inspection} & Retains all coins, both receiver payloads, and both sender commitments even in the output-only game \\
Representations and prepared signatures & Per-issuer hash \(H\); uniform real inner matrices & In \S\ref{sec:fresh}--\S\ref{sec:programming}, \(v_T\) is sampled independently of, and is not reused as, the label secret in~\eqref{eq:paired} \\
\bottomrule
\end{tabular}
\end{center}

In particular, Lemma~\ref{lem:hiding} never compares a commitment together with a visible
opening seed against a dummy commitment paired with an independently invented seed, and no
statistical step treats a coherent call as a measured list of classical addresses.

\section{What the request can reveal: substitution analysis and sharp setup bounds}\label{sec:obstruction}

Theorem~\ref{thm:main} dispenses with a trusted structured key, yet its proof
changes the public setup distribution. The honest request algorithm stays
the same. Under the real law it must hide the message from an unbounded signer;
under the proof law the reduction recovers it from the request alone. We first
examine two substitutions, then quantify the separation these requirements force
under the hypotheses below.

\subsection{Analysis of naive uniform substitutions}\label{sec:sub-audit}

\paragraph{T\kern.045em wo uniform keys with the old signer map.}
In v1.2.0~\cite{v120}, the transfer key \(K_T\) was uniform while the signer commitment key
\(K_P\) was a genuine LWE sample array used to bind \(J_X\), \(J_d\), and the physical sender
vectors of regenerated packages. Suppose one keeps the old commitment
\((C^t r, y^t r + \Delta b)\) at both keys but samples both uniformly. At a fixed signer key
let \(P_b\) denote the commitment laws and \(d\) the total variation distance of \(P_0\) from
uniform. Translation gives \(\operatorname{TV}(P_0,P_1)\le 2d\). If the key binds, the two
supports are disjoint, so \(\operatorname{TV}(P_0,P_1)=1\). Averaging over a uniform key
therefore forces
\[
 \Pr_{\mathrm{URS}}[\text{old signer map binds}]
 \le 2\mathbb E d \le 2^{(M-L)/2} = 2^{-31M/2}.
\]
Inspection certifies only that some tape regenerates the package. It cannot settle
which of two conflicting openings fixes the claimed input or vector. This is a
failure of the literal substitution in the v1.2.0 proof, not a limitation on other
blindness arguments.

\paragraph{Statistically close gadget matrices.}
Fix a gadget \(G_0\in\mathbb Z_P^{b_0\times h_0}\) of output block width \(h_0\)
(for a binary gadget, \(h_0=b_0w\)). Draw \(A_0\) uniformly from
\(\mathbb Z_P^{b_0\times m_0}\) and independently draw a uniform binary mask
\(P'\in\{0,1\}^{m_0\times h_0}\). By~\eqref{eq:hash} applied column by column,
\([A_0\mid G_0-A_0P']\) has width \(m_0+h_0\) and lies within
\(\frac{h_0}{2}\sqrt{P^{b_0}2^{-m_0}}\) of uniform. This comparison is separate
from the private sampler in \S\ref{sec:sampling}. However,
an auxiliary lift attached to a public string yields no information about \emph{which opening
generated} a fresh statistically hiding request beyond what the request itself carries at
that string: in the binary test of \S\ref{sec:list-bounds} below, the recovery error is at
least \((1-\delta-\operatorname{TV}(\mu,\nu_s))/2\), so an exponentially close setup
replacement cannot supply accurate recovery.

\paragraph{Why the computational switch works.}
Writing \(\mu\) for the real uniform array law and \(\nu_s\) for the programmed law
\([C\mid Cv_T+e_T]\), Lemma~\ref{lem:binding} and~\eqref{eq:width} give
\[
 \nu_s(\mathcal B)=1,\qquad
 \mu(\mathcal B)\le 2^h(2W)^{-L},\qquad
 \operatorname{TV}(\mu,\nu_s)\ge 1-2^h(2W)^{-L}.
\]
No efficient public test for \(\mathcal B\) is assumed; the switch enters the OMUF bound as
the single signed decision-LWE gap \(g(D_K)\), while the bad-string charge \(\beta_P\)
belongs solely to statistical blindness with no deletion of bad strings in the OMUF proof.

\subsection{Sharp request-only list bounds for fixed setup laws}\label{sec:list-bounds}

Let \(c\) denote the external public setup on a finite common alphabet, with real law \(\mu\)
and proof law \(\nu_s\). Let \(z\) be any allowed public context under signer control
(including its verification key, common field, and any greeting), and let \(P_{c,z,m}\) be
the law of the honest first message (or public rejection) on \(m\), using the same honest
algorithm at fixed \((c,z,m)\) in both experiments. Set
\[
 d(c)=\max_{z,m,m'}\operatorname{TV}(P_{c,z,m},P_{c,z,m'})
\]
over allowed pairs of equal public lengths (and zero if empty). One-start statistical
blindness with half-trace-distance bound \(\delta\) implies \(\mathbb E_\mu d\le\delta\): an
unbounded classical signer seeing \(c\) may choose a maximizing context and pair, record the
request, and stop, and classical setup labels average trace distances.

After drawing \(c\gets\nu_s\), jointly prepare \(z\), an ordered tuple
\((m_1,\ldots,m_t)\) of \(t\ge2\) distinct messages, and any auxiliary state
(including setup randomness, prior history, issuer secrets, or a private quantum
register). Require \emph{pairwise admissibility}: for every realized tuple and
every \(i\ne j\), the pair \((m_i,m_j)\) has equal public lengths and is among
the pairs defining \(d(c)\) at this same \(z\). This holds for the fixed-width
message space here. Only then draw an independent uniform index \(i\in\{1,\ldots,t\}\)
and a fresh honest request \(x\gets P_{c,z,m_i}\) with independent coins. A procedure
receiving \(x\) and the prior data outputs at most \(b\) indices, \(1\le b<t\) (and may
abstain), succeeding if \(i\) is listed.

Fix \(c,z\), and the tuple, and write \(P_i=P_{c,z,m_i}\). Averaging over the conditional
auxiliary state and subsequent processing yields common inclusion probabilities
\(a_i(x)\in[0,1]\) with \(\sum_i a_i(x)\le b\). For any \(j\),
\[
 \sum_i\mathbb E_{P_i} a_i
 \le \mathbb E_{P_j}\sum_i a_i+\sum_{i\ne j}\operatorname{TV}(P_i,P_j)
 \le b+(t-1)d(c).
\]
Put \(a=b/t\), \(\tau=(t-b)/(t-1)>0\), and \(r(c)=\min(1,d(c)/\tau)\). Capping conditional
success at one gives
\begin{equation*}\tag{A}\label{eq:pointwise-cap}
 p(c)\le a+(1-a)r(c),\qquad
 \mathbb E_\mu r\le u=\min(1,\delta/\tau).
\end{equation*}

The optimization below concerns information channels, not realizability by
signature protocols. It does not preclude setup-free proofs that need no
request-only recovery.

\begin{theorem}[Sharp fixed-law list recovery]\label{thm:list}
Over all finite request channels satisfying \(\mathbb E_\mu d\le\delta\) and all (possibly
unbounded or quantum) request-only list procedures, the sharp envelope is
\begin{equation*}\tag{B}\label{eq:fixed-law}
 p_{\mathrm{list}}\le a+(1-a)\,F_{\mu,\nu_s}(u),\qquad
 F_{\mu,\nu_s}(u)=
 \max_{\substack{0\le r(c)\le1\\\sum_c\mu(c)r(c)\le u}}
 \sum_c\nu_s(c)r(c).
\end{equation*}
In particular, writing \(\Delta_s=\operatorname{TV}(\mu,\nu_s)\),
\begin{equation*}\tag{C}\label{eq:scalar-tv}
 p_{\mathrm{list}}\le
 \min\left\{1,\,\frac{b}{t}+\frac{t-1}{t}\delta+\frac{t-b}{t}\Delta_s\right\},
\end{equation*}
which is jointly sharp for all \(t,b,\delta,\Delta_s\) when only these scalars are fixed. In
the binary case (\(t=2,b=1\)) with recovery error \(\epsilon\),
\begin{equation*}\tag{D}\label{eq:binary-gap}
 \Delta_s\ge 1-2\epsilon-\delta.
\end{equation*}
\end{theorem}

\begin{proof}
Equation~\eqref{eq:pointwise-cap} gives the upper bound in~\eqref{eq:fixed-law}, even
for quantum procedures. To see where a channel should spend its allowed variation,
consider the linear program \(F_{\mu,\nu_s}(u)\). An optimum sets
\(r(c)=1\) on all \(\mu\)-null points and then fills in descending order of the ratio
\(\nu_s(c)/\mu(c)\), splitting at most one atom; exchanging equal \(\mu\)-mass from a lower
ratio to a higher unsaturated ratio proves optimality.

For attainability of~\eqref{eq:fixed-law}, fix one context and at setup \(c\) send with
probability \(r(c)\) a uniform \(b\)-subset containing \(i\), and otherwise an independent
uniform \(b\)-subset; the procedure outputs the received subset. For any \(i\ne j\), the mass
difference is \(r(c)\binom{t-2}{b-1}/\binom{t-1}{b-1}=\tau r(c)\) and the success probability
is \(a+(1-a)r(c)\), so every feasible vector \(r\) is realized by an information channel
(approximated arbitrarily closely from below by finite fair-coin channels, though yielding no
signature scheme).

For~\eqref{eq:scalar-tv}, boundedness \(0\le r(c)\le1\) gives
\(F_{\mu,\nu_s}(u)\le\min(1,u+\Delta_s)\). Joint sharpness including saturation is attained
by three atoms of masses \((1-\Delta_s,\Delta_s,0)\) under \(\mu\) and
\((1-\Delta_s,0,\Delta_s)\) under \(\nu_s\), with \(r=0,1\) on the two exclusive atoms and
\(r=\min(1,u/(1-\Delta_s))\) on the common atom whenever \(1-\Delta_s>0\). Setting
\(t=2,b=1,p_{\mathrm{list}}=1-\epsilon\) yields~\eqref{eq:binary-gap}. A conditional recovery
procedure must multiply by the probability of its conditioning event before applying these
bounds.
\end{proof}

\subsection{Uniform strings and exact min-entropy deficit}\label{sec:min-entropy}

Let \(\mu\) be uniform on \(N_s=2^s\) public strings and suppose
\(H_\infty(\nu_s)=-\log_2\max_c\nu_s(c)\ge k\) for \(0\le k\le s\). Set \(m_*=2^{-k}\),
\(A=N_s u\), \(a_0=\lfloor A\rfloor\), and \(f=A-a_0\). The sharp maximum of
\(F_{\mu,\nu_s}(u)\) in~\eqref{eq:fixed-law} over all such programmed laws is
\begin{equation*}\tag{E}\label{eq:exact-minent}
 \min(1,a_0 m_*)+f\min\bigl(m_*,(1-a_0 m_*)_+\bigr).
\end{equation*}
Indeed, for any \(\nu_s\), the optimal assignment places \(r=1\) on its \(a_0\) heaviest
atoms and \(r=f\) on the next atom if one exists, and concentrating mass up to the atom cap
\(m_*\) in that order attains~\eqref{eq:exact-minent} (using \(N_s m_*\ge1\)). For integer
\(k\),~\eqref{eq:exact-minent} simplifies to \(\min(1,2^{s-k}u)\). Whenever
\(p_{\mathrm{list}}>b/t\) and \(\delta>0\), the necessary public setup \emph{min-entropy
deficit} satisfies
\begin{equation*}\tag{F}\label{eq:minent-deficit}
 s-H_\infty(\nu_s)\ge
 \max\!\left(0,\log_2\frac{t p_{\mathrm{list}}-b}{(t-1)\delta}\right).
\end{equation*}
For \(\delta=0\), a full-support real law precludes exceeding \(b/t\), and for perfect list
recovery every programmed point must have \(d(c)\ge\tau\), so its real support mass is at
most \(\delta/\tau\). For a uniform message index, optimal singleton guessing with quantum
auxiliary information defines conditional min-entropy \(H_{\min}(i\mid\mathrm{view})=-\log_2
p_{\mathrm{guess}}\), bounded below under an unchanged setup by
\(-\log_2\min\{1,1/t+(t-1)\delta/t\}\); by contrast,~\eqref{eq:exact-minent}--\eqref{eq:minent-deficit}
govern the public setup law before seeing its value.

\subsection{Consequences, reply-law erasure, and setup-free scope}\label{sec:consequences}

\paragraph{Application to our URS.}
Fix two valid messages differing at one bit. At fixed \(\mathcal K\), all other request
components are common independent factors, while the varying component costs at most
\(2d_{\mathcal K}\). Thus this pair experiment has \(\delta_1=2^{-31M/2}\) even for
signer-chosen contexts. Perfect assignment in the programmed law forces
\(\Delta_s\ge 1-\delta_1\) and an entropy deficit of at least \(31M/2\) bits
by~\eqref{eq:binary-gap} and~\eqref{eq:minent-deficit} (and for arbitrary messages,
\(n\delta_1\) by telescoping; with \(t=2^n\) and unchanged setup, a list of size \(b\)
achieves at most \(b2^{-n}+n\delta_1\)). Our actual switched array satisfies the stronger
support bound \(s-H_\infty(\nu_s)\ge L\log_2(2W)-h\). At \(n=64\), the binary request bound
forces a deficit of at least \(80{,}600\) bits, whereas the actual programmed support has a
deficit of at least \(3{,}156{,}480\) bits. This entropy reduction occurs only in the proof.

\paragraph{Classical versus coherent access.}
An algorithm that assigns correctly on every basis request while computing a coherent XOR
must in particular satisfy Theorem~\ref{thm:list} on classical basis requests, whereas a
purely coherent proof with no such recoverable output need not. Conversely, classical
single-address marginals alone do not determine a coherent XOR channel: for example, on a
two-point domain, a random constant bit and a random bit XOR the input have identical
pointwise marginals yet impart opposite relative phases to a minus target on a plus address.
Sections~\ref{sec:channels}--\ref{sec:table} therefore analyze two-address laws, degree-\(Q\)
interpolation, and unmeasured address projections.

\paragraph{Erasure without an explicit decoder.}
Hold all prior setup and context fixed, and for a sender holding two bits let \(R_{00,x}\)
and \(R_{e_i,x}\) denote its full reply laws when both bits are zero or only bit \(i\) is
one; put \(d_i(x)=\operatorname{TV}(R_{00,x},R_{e_i,x})\). For any fixed honest receiver
coins producing \(x\) on choice \(i\), data processing gives \(d_i(x)\ge 1-\alpha_0-\alpha_1\)
for decoding errors \(\alpha_0,\alpha_1\). Under perfect correctness every point in the
common support of both choices has \(d_0(x)=d_1(x)=1\), carrying mass at least
\(1-\operatorname{TV}(P_0,P_1)\) under each request law. If a proof mode enforces
\(\min_i d_i(x)\le\rho<1\) except with probability \(\xi\) and each mean error over a uniform
honest side is at most \(\alpha'\), then choosing the side of larger distance errs with
probability at most \(\xi+2\alpha'/(1-\rho)\) by Markov's inequality, to
which~\eqref{eq:binary-gap} applies.

For the simulator implication, fix the prior data and \(x\). Require one
assigned side \(s\in\{0,1\}\) determined by these data, fixed across all
payload pairs and independent of the simulator's fresh coins. For every
pair the simulated reply law may use only payload \(s\) and must be within
\(\zeta<1/2\) of the true law. Changing only payload \(1-s\) thus leaves
\emph{one identical simulated law}; the triangle inequality gives
\(d_{1-s}(x)\le2\zeta\). Resampling the side would not justify this step.
Lemma~\ref{lem:assignment} fixes the side even off support. In~\eqref{eq:transfer}
the unassigned bit costs at most \(8^{-J}\), and the assigned bit decodes
perfectly with an honest opening.

\paragraph{Setup-free scope.}
If the external string is empty, then \(\Delta_s=0\). Issuer-supplied public data (including
a greeting) belong to \(z\), issuer secrets belong to the auxiliary state, and user-supplied
salts belong to \(x\); none changes Theorem~\ref{thm:list}. Allowing the signer to pick an
LWE transfer key with a known witness would let it decode requests directly, which is why the
unbiased external URS matters. Neither a single invocation nor a constant advantage
factor by itself entails request-only recovery. Thus Theorem~\ref{thm:list} gives no
general impossibility for plain-model blind signatures, black-box or otherwise.
Katsumata, Nishimaki, Yamada and Yamakawa~\cite{knyy} obtain two messages in the
plain model under different assumptions and with a different simulation interface.
It remains open to remove the URS here while retaining two classical messages and a
tight reduction to quartic-modulus plain LWE without a random oracle or NIZK. The
question includes unrestricted polynomial concurrency, statistical blindness with
observable selective abort and coherent issuance with adaptive classical disclosure.

\section{Relation to earlier work}\label{sec:literature}

Table~\ref{tab:comparison} separates two kinds of access. Quantum queries to a
random oracle do not imply coherent issuance. Our construction, reduction and
list bound use no external preprint as a proof premise.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}c>{\raggedright\arraybackslash}p{.21\linewidth}>{\raggedright\arraybackslash}p{.41\linewidth}@{}}
\toprule
Construction & Moves & Setting & Distinguishing feature \\
\midrule
Hauck et al.~\cite{hkln} & 3 & ROM & Standard SIS; classical issuance. \\
Katsumata et al.~\cite{knyy} & 2 & Plain model & Quantum ZK simulator against classical adversaries. \\
Agrawal et al.~\cite{aksy} & 2 & ROM & One-more ISIS variant with NIZK. \\
del Pino--Katsumata~\cite{dpk} & 2 & CRS, QROM & Lattice trapdoor sampling and NIZK. \\
Katsumata et al.~\cite{krs} & 2 & ROM & Pairing groups, not lattice assumptions. \\
Brandt et al.~\cite{bhkr} & 4 & Nonprogrammable RO & Pairing-free DDH; logarithmic loss in signing queries. \\
Kloo\ss{} et al.~\cite{klr} & 4 & ROM & Pairing-free DL; reduction uses rewinding. \\
Ciampi et al.~\cite{cdv} & 2 & Global NPRO & One-way functions; GUC security. \\
Boneh--Kim~\cite{bk} & 2 & NIZK setup & Two-key FHE compiler preserves the signature format. \\
BRaccoon~\cite{braccoon} & 4 & Public parameters, ROM & Raccoon verification with enlarged parameters; homomorphic encryption and NIZKs. \\
Feneuil et al.~\cite{fpr} & 2 & ROM & ML-DSA issuer; SmallWood+ proof of knowledge. \\
\midrule
\textbf{This work} & \textbf{2} & \textbf{T\kern.045em ransparent URS} & Plain LWE; no RO or NIZK. Statistical blindness, coherent issuance, single-run \(K<9.891\), zero additive error. \\
\midrule
\multicolumn{4}{@{}l}{\textbf{Lower bounds} (not constructions)} \\
Fischlin--Schr\"oder~\cite{fs} & 3 & Restricted reductions & Statistical blindness and signature-derivation checks; see text. \\
Dietz et al.~\cite{dkt} & 2 & Generic groups, ROM & Superpolynomial message space and logarithmically many RO queries by completion and verification together. \\
\bottomrule
\end{tabular}
\caption{Moves count individual issuance messages. Settings identify the relevant setup or oracle, not a common security experiment. The last two rows apply only under their respective hypotheses.}
\label{tab:comparison}
\end{table}

\subsection{\texorpdfstring{T\kern.045em}{T}wo messages, private evaluation and setup}

Fischlin~\cite{fischlin} gives concurrent two-message blind signatures in the
CRS model. Our first version~\cite{original} followed the commit, sign and
prove approach. At CRYPTO 2011 Garg, Rao, Sahai, Schr\"oder and Unruh~\cite{grssu}
already used two-message secure function evaluation for blind signing, combining
garbling and oblivious transfer (OT) with ZAPs and complexity leveraging. Here
total request assignment, paired inspection, simultaneous URS binding and local
equations replace generic proofs and trusted structured setup. Coherent access
requires a joint comparison at two addresses in one call.

In the round-optimal standard-model scheme of Garg and Gupta~\cite{gg}, the
signer generates the reference string. Fuchsbauer, Hanser and Slamanig~\cite{fhs}
also support partial blindness. For malicious keys their guarantee relies on an
interactive DDH variant (Assumption~1), unlike our unconditional statistical bound.
Ciampi, Della Monica and Visconti~\cite{cdv} achieve round-optimal global universal
composability with a global nonprogrammable random oracle (gNPRO). Our security is
game-based and oracle-free. The universal one-round blinders of Boneh and Kim~\cite{bk}
preserve arbitrary signature formats via two-key fully homomorphic encryption and
zero-knowledge proofs. We privately evaluate a dedicated signing algorithm.

Katsumata, Nishimaki, Yamada and Yamakawa~\cite{knyy} obtain round-optimal
blind signatures in the plain model by combining classical and quantum
standard assumptions with a blind-signature-conforming zero-knowledge argument
and a quantum simulator against classical adversaries; the obstruction in
\S\ref{sec:obstruction} does not exclude that route.

\paragraph{Limits of the lower bounds.}
For statistically blind three-move schemes with statistical signature-derivation
checks, Fischlin and Schr\"oder~\cite{fs} exclude specified black-box reductions
to hard noninteractive problems, including resetting reductions with restricted
cross-resets. Dietz, Kastner and Tessaro~\cite{dkt} consider two moves in
Maurer's generic group model and the ROM. Their Theorem~3.1 requires, among
other conditions, a superpolynomial message space and a logarithmic bound on
the \emph{combined} random-oracle queries of the user's second algorithm and
the verifier. Neither result requires structured setup for all two-message
lattice schemes. We do not assume uniqueness as in Section~9 of the extended
version of Pass~\cite{pass}: distinct signatures for one key and message may
verify, but each needs a separate eligible call.

\subsection{Abort visibility, concurrency and the quantum interface}

Camenisch, Neven and shelat~\cite{cns07} define selective-failure blindness
in their work on adaptive OT. In their two-session game and the formulation
of Fischlin and Schr\"oder~\cite{fs09}, the signer learns which sessions
failed after issuance; it receives both signatures only on joint success.
Gorski and Hanzlik~\cite{gh} highlight the importance of observable failures.
Here the signer sees each success flag even without a release. We compare
the full view, including entangled memory, without conditioning on success.
Releases hide only the assignment within a common successful set, not that
set or differing label lists.

PI-Cut-Choo~\cite{picut} uses parallel-instance cut-and-choose to lift
logarithmic to polynomial concurrency in its framework, whereas our paired inspection checks a
reply and fixes a common output in the blindness proof. Rai-Choo!~\cite{rai}
gives concurrent round-optimal blind and partially blind signatures from CDH
with pairings. Brandt, Hofheinz, Kloo\ss{} and Reichle~\cite{bhkr} obtain
tight four-move blind signatures in pairing-free groups under DDH with
\(O(\log Q_S)\) loss using a nonprogrammable random oracle. Kloo\ss{}, Lai
and Reichle~\cite{klr} construct concurrently secure four-move pairing-free blind
signatures under DL in the ROM via rewinding-based arguments of inequality.
Fuchsbauer, Regen and Wee~\cite{frw} give round-optimal threshold blind
signatures without random oracles using pairings in the algebraic group model;
independent issuer keys with adaptive classical disclosure here do not form a
threshold signer.

CSI-Otter~\cite{otter} gives isogeny-based blind and partially blind
signatures with polylogarithmic concurrency, while Tanuki~\cite{tanuki} and
Wombat~\cite{wombat} develop concurrent frameworks from post-quantum group
actions. These rely on group-action assumptions rather than the plain-LWE
sample law of \S\ref{sec:parameters}.

Our coherent issuance model adapts the quantum chosen-message superposition
framework of Boneh and Zhandry~\cite{bz13} to two-message blind issuance: the
requester may superpose the entire issuance address on a fresh erased affine
tape per call, whereas the honest user in the blindness experiment has
classical ports. Neither experiment permits coherent disclosure or reuse of
erased tapes, and we sign classical messages rather than quantum states as
studied by Alagic, Gagliardoni and Majenz~\cite{agm}.

\subsection{Lattice signatures, proof systems and technical lineage}

Hauck, Kiltz, Loss and Nguyen~\cite{hkln} give a three-round lattice
construction under SIS in the ROM. Agrawal, Kirshanova, Stehl\'e and
Yadav~\cite{aksy} give a round-optimal variant using NIZKs and the one-more
ISIS assumption of their revised Definition~4.1. Del Pino and
Katsumata~\cite{dpk} build blind and partially blind signatures via trapdoor
sampling with NIZKs in the QROM (where quantum access to a random oracle is
distinct from coherent access to the signing operation). Katsumata, Reichle
and Sakai~\cite{krs}, by contrast, work in asymmetric pairing groups with
CDH, DDH or SXDH depending on the ROM construction. Beullens, Lyubashevsky,
Nguyen and Seiler~\cite{blns} combine structured lattices and zero knowledge;
Bootle, Lyubashevsky, Nguyen and Sorniotti~\cite{bootle} derive blind signatures
from short-preimage assumptions and proofs of knowledge in their credential
framework. BRaccoon~\cite{braccoon} keeps the Raccoon verification relation
with enlarged parameters, using linearly homomorphic encryption and NIZKs.
Feneuil, Provin and Rivain~\cite{fpr} build blind ML-DSA signatures via
SmallWood+ zero-knowledge proofs of knowledge, and Blazy, Mallordy and
Wen~\cite{bmw} remove zero-knowledge proofs from the \emph{final signature}
using a lattice \(\Sigma\)-protocol. We do not approach the concrete sizes of
these practical schemes; our contribution is asymptotic and eliminates both
random oracles and NIZKs while using only a transparent URS.

\paragraph{Issuance on random messages.}
In the non-interactive blind signature setting of Baldimtsi, Cheng, Goyal and
Yadav~\cite{bcgy}, a recipient extracts a signature on a random message from
an asynchronously generated object. Hanzlik, Paracucchi and Zanotto~\cite{hpz}
garble signing with non-interactive OT for this functionality, and Wang and
Tan~\cite{wt} relate randomized one-more ISIS to single-secret LWE with a
non-interactive blind signature application. In our protocol the user selects
its message prior to requesting and may repeat it; the matching experiment
covers chosen messages and coherent calls.

\paragraph{Technical lineage.}
Peikert, Vaikuntanathan and Waters~\cite{pvw08} use dual-mode encryption
for oblivious transfer. Our construction in \S\ref{sec:maps}
recasts both request transfer and parity-shared signer commitment on a single
transparent uniform matrix with simultaneous real-world binding and pointwise
programmed hiding. The gadget and branching-program viewpoint follows Peikert
and Shiehian~\cite{ps}, while Waters, Wee and Wu~\cite{www} develop shifted
multi-preimage sampling and dual-mode NIZKs from LWE; our sampler instead
counts a weighted integer ball and corrects a single syndrome via a short
deterministic lift. The private tree, prepared banks, and orthogonal address
decompositions build on our prior work on multi-user signatures and coherent
signing~\cite{pwmu,pwse}. The security experiments, affine garbling,
degree-\(Q\) interpolation, and projection arguments extend our earlier
preprint versions~\cite{original,previous,v120} (released under CC BY 4.0).
The contribution here is how the two maps fit together. A transparent URS
supports statistical blindness under selective abort, while a single switch
of that string suffices for the setup step of the coherent OMUF proof. At
quartic plain-LWE modulus the single-run reduction has loss
\(K=262144/26505<9.891\) and zero additive error. The protocol needs neither
a NIZK nor a random oracle. We claim no separate priority for two-message
issuance, garbling, concurrency or selective-failure blindness.

\section*{Reproducible finite checks}
To reproduce the 29 deterministic check groups, run
\texttt{python3 -I -B -W error verify.py} under Python 3.8 or later.
The script uses only the standard library, with no file or network I/O.
The reproduction section of \texttt{README.md} maps
older equation numbers in the verifier comments to this edition.

The checks cover parameter margins, URS serialization, joint leftover hashing,
exact bad-key sets, simultaneous binding, programmed hiding and disclosure on
empty fibers. Small examples test transfers, signed matrix digits, weighted
ball sampling, local encrypted tree equations, garbling, paired inspection and
balanced releases. Other groups check coherent XOR channels, interpolation,
matching, exact fixed-law list capacity, min-entropy thresholds and the signed
20-bit mixture. These are finite checks, not a proof assistant or a full-size
implementation. They certify neither the LWE assumption nor the asymptotic
theorem. In the shared-array example one can see both roles of the same
witness: it assigns a side even to malformed requests and accounts for the
shift in a signer share.

\paragraph{Lean~4 formalization.}
The companion Lean~4 archive \texttt{QuarticBlindSigPlainLWE.tar.gz} (hosted on Zenodo
under Concept DOI \href{https://doi.org/10.5281/zenodo.25903251}{\texttt{10.5281/zenodo.25903251}})
formalizes finite-model counterparts of all six numbered statements---Theorem~\ref{thm:main},
Lemmas~\ref{lem:assignment}--\ref{lem:hiding}, Corollary~\ref{cor:twomatrix}, and
Theorem~\ref{thm:list}---exported under the universal root
\texttt{QuarticBlindSigPlainLWE.\allowbreak transparent\_issuance} together with the five
statement roots listed in \texttt{SCOPE.md}. For both the shared and two-matrix
public-string layouts, the universal theorem covers correct issuance, statistical blindness,
and the full finite one-more unforgeability inequality with factor $262144/26505$ and zero
additive remainder across arbitrary finite requester circuits, workspaces, and positive clock
bounds, while a noncomputably chosen truth-table realization (\texttt{tableRealization})
supplies the concrete protocol witness. As documented in \texttt{SCOPE.md}, uniform QPT/PPT
Turing-machine runtime, efficient single-forward execution complexity, raw-byte parsing of
malformed inputs, and plain decision-LWE hardness remain outside Lean; verify the archive
offline via \texttt{audit.py~{-}{-}standalone}.

\section*{Author contributions and use of AI}
\begingroup
\small
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean 4 formalization, verification scripting, and manuscript preparation.
\par\endgroup

\end{document}